\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[width=5.72in,height=8.3in,headheight=15pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{booktabs,microtype,xcolor}
\definecolor{navy}{RGB}{28,62,107}
\usepackage[unicode,colorlinks,linkcolor=navy,citecolor=navy,urlcolor=navy,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Integral points and persistent Chabauty--Kim classes on punctured lines},pdfauthor={},pdfsubject={Arithmetic geometry},pdfkeywords={Chabauty--Kim method, integral points, local Kummer maps, punctured curves}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theorema}{Theorem A}
\newtheorem*{theoremb}{Theorem B}
\newtheorem*{theoremc}{Theorem C}
\newtheorem*{theoremd}{Theorem D}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\C}{\mathbf C}

\newcommand{\PP}{\mathbf P}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\XX}{\mathcal X}
\newcommand{\YY}{\mathcal Y}
\newcommand{\CC}{\mathcal C}
\newcommand{\DD}{\mathcal D}
\newcommand{\OO}{\mathcal O}
\newcommand{\SSel}{\operatorname{Sel}}
\newcommand{\Qp}{\mathbf Q_p}
\newcommand{\Zp}{\mathbf Z_p}
\newcommand{\Qbar}{\overline{\mathbf Q}}
\newcommand{\Ql}{\mathbf Q_\ell}
\newcommand{\Zl}{\mathbf Z_\ell}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\ol}{\overline}
\newcommand{\Loc}{\operatorname{loc}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\Disc}{\operatorname{disc}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}

\allowdisplaybreaks[2]
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.25em}}
\makeatother
\begin{document}
\thispagestyle{plain}
\begin{center}
\LARGE\bfseries
Integral points and persistent\\
Chabauty--Kim classes\\
on punctured lines
\end{center}
\begin{abstract}
Remove the zeros of $T^3-5TZ^2-5Z^3$ from the integral projective line. The integral points are $\infty$ and $-1$. At $p=3$ the Chabauty--Kim locus at every positive depth consists of these two points and $0$. The extra rational point supplies its own global path torsor at every depth. Its local class is already distinct from the integral classes at depth one. The boundary is regular and irreducible, and its primitive binary discriminant is minimal under all rational coordinate changes. These facts give counterexamples to eventual equality for the published model convention allowing reduced horizontal boundaries with nonreduced special fibres.

We characterize the rational paths responsible for this failure. For a regular boundary the criterion is a finite list of binary form equations. We construct arbitrarily large discrepancies at prescribed sets of primes and determine all depths for scaled roots of unity. With three rationally defined factors we bound every locus by the zeros of one binary form, uniformly in the prime, and prove equality for a density-one family. In positive genus we use the graph comparison of Betts and Dogra to show that local depth two detects individual boundary contacts.
\end{abstract}

{\small\tableofcontents}

\section{Introduction}\label{sec:intro}

Consider the following binary cubic and open arithmetic surface:
\begin{equation}\label{eq:opening}
 F(T,Z)=T^3-5TZ^2-5Z^3,\qquad
 \XX=\PP^1_{\Z}\setminus V(F).
\end{equation}
The coordinate is $t=T/Z$. The section $[1:0]$ is the base point. An integral point is a primitive pair $[A:B]$ with $F(A,B)=\pm1$. In particular the rational point $0=[0:1]$ fails this test at exactly one prime, namely $5$.

The nonabelian unipotent test at $5$ has a different answer. In a splitting field all three roots of the affine cubic have valuation $1/3$, with $v_5(5)=1$. The local path torsor from $\infty$ to $0$ sees the differences of these three numbers. Every difference is zero. This calculation at the abelian level determines the answer in every unipotent quotient at coefficient primes different from $5$. The rational point therefore gives a compatible series of global classes with integral local representatives. At $5$ we may take $\infty$ as the representative. At every other place we may take $0$ itself.

Write $L_{n,p}(\XX)$ for the Chabauty--Kim locus with the integral local conditions of Balakrishnan, Dan-Cohen, Kim and Wewers \cite[\S\S2.1--2.7]{BDCKW}. We specify conventions in Section~\ref{sec:setup}. Here $n$ is the depth for the lower central series, and $p$ is an odd prime of good reduction for the pointed open curve. We give our main example first.

\begin{theorema}
For \eqref{eq:opening} the following equalities hold:
\[
 \XX(\Z)=\{\infty,-1\},\qquad
 L_{n,3}(\XX)=\{\infty,-1,0\}\quad(n\ge1).
\]
For every odd $p\ne5,7$, the point $0$ belongs to all $L_{n,p}(\XX)$, and the local classes of the three displayed points are distinct already at depth one.

The boundary is an irreducible regular scheme. Its absolute primitive binary discriminant is strictly smaller than that obtained by any coordinate change in $\PGL_2(\Q)\setminus\PGL_2(\Z)$. There is no rational coordinate in which both $0$ and $\infty$ extend to integral points of the complement of the transformed horizontal boundary.
\end{theorema}

We will prove the exact assertion at $3$ by a logarithmic equation in a cubic algebra. It gives one simple zero in each of the three permitted residue discs. The point count on the integral surface follows at once, with no separate solution of the associated cubic Thue equation.

\subsection{Which conjectures are involved?}

In genus zero the first alternative of \cite[\S2.1]{BDCKW} uses the complement in $\PP^1_{\Z}$ of a reduced horizontal divisor with at least three complex points. In \eqref{eq:opening} the divisor is even regular. Its fibre at $5$ is a triple point. The distinction between reducedness of the divisor and geometric reducedness of every fibre is essential.

Theorem~A contradicts Conjecture~3.1 in \cite{BDCKW} for this alternative. It also disproves the surjectivity assertion (SGK) in \cite[\S3.3]{BDCKW}. Indeed the extra global class is everywhere locally represented by integral points and its localization at $p$ separates it from both global integral classes. In particular a failure of local injectivity at the coefficient prime cannot account for this example.

The same point also contradicts Conjecture~1.7 of Betts, Kumpitsch and L\"udtke \cite{BKL} with $S=\varnothing$ under their Definition~1.5. The path comes from a rational point, and we give actual local representatives simultaneously for the entire unipotent group. Thus taking closed local images or the scheme-theoretic image of global localization retains this point. We distinguish that statement from a comparison of arbitrary image functors in Section~\ref{sec:images}.

The example concerns integral points on an affine curve. It makes no assertion against the projective conjecture, a version with everywhere \'etale boundary, or a statement about the full profinite fundamental group. A unipotent path admitting an invariant representative can lose information carried by finite torsors. We give a concrete finite Kummer test illustrating the difference in Section~\ref{sec:finite}.

\subsection{Rational paths and integral coordinates}

Let the boundary be given by a monic separable integral polynomial $f$ of degree $d\ge3$, homogenized to $F$. Write $\alpha_i$ for its geometric roots. At a finite prime $\ell$ put
\[
 c_{\ell,i}([A:B])=v_\ell(A-B\alpha_i)
\]
in a splitting field for a primitive pair, with $v_\ell(\ell)=1$. When speaking of a rational point we always exclude the boundary. Let $\mathcal P$ denote the set of rational points satisfying
\begin{equation}\label{eq:openingtest}
 c_{\ell,i}(x)=c_{\ell,j}(x)
 \qquad\text{for every }\ell\text{ and all }i,j .
\end{equation}

\begin{theoremb}
Fix a good odd $p$. A rational point belongs to $\mathcal P$ if and only if it is integral at $p$ and its own global path class meets the Selmer conditions at some positive depth. In that case it does so at every depth and every good odd prime.

If the boundary is regular, let $R$ consist of primes at which all its geometric points have a single reduction. Then
\[
 \mathcal P=\left\{[A:B]\in\PP^1(\Q):
 |F(A,B)|=\prod_{\ell\in J}\ell\text{ for some } J\subseteq R\right\},
\]
with primitive coordinates understood. A nonintegral point of $\mathcal P$ cannot be made integral together with $\infty$ by a rational coordinate change. If the boundary is regular and reducible then $\mathcal P=\XX(\Z)$.
\end{theoremb}

The condition on the point's \emph{own} path is crucial. A different global class could have the same localization at $p$. Also, a local point passing a global test might have no rational coordinate. We will bound such points by a separate argument.

\subsection{Variation of the model and the depth}

A coordinate dilation preserves the conditions \eqref{eq:openingtest} on the common generic fibre. It can change the list of integral sections. For two models related by a dilation that is a unit at $p$, we can in fact compare the full Selmer problems. At the other primes the integral local image on a pointed punctured line is a singleton, including at primes of bad reduction.

\begin{theoremc}
Let $\mathcal S$ be a nonempty finite set of odd primes. For arbitrarily large $k$ there are $k+1$ integral models of the same pointed punctured line, indexed by $0\le j\le k$. Each has good reduction throughout $\mathcal S$. At every $p\in\mathcal S$ and every depth their loci are one common set of $k+1$ rational points. These give pairwise distinct local classes at depth one. Exactly $k+1-j$ of the points are integral on model $j$.
\end{theoremc}

Another family exhibits the role of torsion. For $m\ge3$ remove the $m$ points $M\zeta$ with $\zeta^m=1$, where $M$ is a positive integer. For every odd $p\nmid mM$ the locus at every positive depth is $\{0,\infty\}$. Only $\infty$ is integral if $M>1$. In this case $0$ and $\infty$ have equal depth-one classes. We also give an example with a rational puncture and a quadratic orbit where two distinct depth-one classes persist.

\subsection{A uniform bound and a positive result}

Suppose that $f=F_1\cdots F_r$ is a product of monic integral polynomials of positive degrees $d_i$. We require squarefreeness over $\Q$ but do not require the factors to be irreducible. If $r\ge3$, choose any three factors and number them first. Set
\[
 D_*=\frac{d_1d_2d_3}{\gcd(d_1,d_2,d_3)}.
\]

\begin{theoremd}
Some nonzero integral binary form of degree at most $2D_*$ vanishes on $L_{n,p}(\XX)$ simultaneously for all positive depths and good odd primes. It has at most $2D_*-1$ distinct geometric zeros. At most $D_*$ rational points occur in all these sets combined.

For fixed degrees, among the ordered tuples with all coefficients of absolute value at most $B$, the proportion failing
\[
 L_{n,p}(\XX)=\XX(\Z)=\{\infty\}
\]
for at least one admissible $(n,p)$ is $O_{d_1,\ldots,d_r}(B^{2-r})$.
\end{theoremd}

The proof produces a reciprocal relation in three weighted variables. It uses the same abelian unit conditions that bound the loci in the examples. It does not require a bound on the orders of the local roots of unity in advance. We also prove exact equality for a family with two nearby rational punctures and a totally real orbit.

\subsection{Positive genus}

Section~\ref{sec:positive} studies the analogous local question for a pointed open curve whose proper compactification has positive genus. We prove that depth two determines the separate contacts with every geometric puncture on any proper flat regular model. This follows from the comparison and graph results of Betts and Dogra \cite{BD}. The key geometric step is to place the residue disc of a section on an attached tree of the marked skeleton.

Consequently, in positive genus the particular global construction used in Theorem~A cannot produce a nonintegral rational point passing at depth two by its own global path. No equality of global loci in positive genus is deduced.

\section{Integral loci and path conventions}\label{sec:setup}

\subsection{The underlying arithmetic problem}

Write $G_K$ for the absolute Galois group of a field $K$ of characteristic zero. We choose decomposition groups when localizing. All cohomology with topological coefficients is continuous. A prime as a subscript on $G$ without a field denotes the local group over $\Q$ at that prime. We use $p$ for the coefficient prime and $\ell$ for a different prime.

We work with a smooth geometrically connected open curve $X/\Q$ specified by a smooth proper compactification $C$ and a reduced divisor of punctures. The models $\XX$ for the genus-zero results are complements of reduced horizontal divisors on $\PP^1_{\Z}$. We assume the base point $b$ is a section over $\Z$. The good primes for this pair are those at which the geometric punctures remain distinct on reduction. We call an odd such prime admissible.

An integral linear change of coordinates takes $b$ to $\infty$. Indeed a section of $\PP^1_{\Z}$ is given by two relatively prime integers up to simultaneous sign, and this column extends to an integral unimodular matrix. A horizontal divisor missing $\infty$ is finite over $\Z$, since it is proper with finite fibres. Its reduced generic fibre is cut out by a monic polynomial $f\in\Q[t]$. The coordinate $t$ is integral on the divisor by finiteness, so the roots of $f$ are algebraic integers. Its coefficients thus lie in $\Z$. The ring $\Z[t]/(f)$ is free over $\Z$ and injects into its generic fibre. Hence the monic equation cuts out exactly the reduced closure. Conversely any monic integral polynomial separable over $\Q$ gives such a divisor. This accounts for all models in the first alternative of \cite[\S2.1]{BDCKW} equipped with an integral base point.

The phrase \emph{integral point} is relative to this model. Over $\Z_\ell$ choose a representative $[A:B]$ with entries in $\Z_\ell$, at least one a unit. Integrality on the open is equivalent to
\begin{equation}\label{eq:primitive}
 F(A,B)\in\Z_\ell^\times,\qquad
 F(T,Z)=Z^d f(T/Z),\qquad d=\deg f .
\end{equation}
Over $\Z$ the unit condition is $|F(A,B)|=1$ in primitive coordinates. For the hyperbolic case we take $d\ge3$. Several local arguments apply to fewer punctures.

\subsection{Torsors and their classes}

Let $U$ be the $\Qp$-pro-unipotent completion of the geometric \'etale fundamental group of $X$ based at $b$. Put
\[
 U^1=U,\qquad U^{m+1}=[U,U^m],\qquad U_n=U/U^{n+1},
\]
where commutator subgroups are closed. Each $U_n$ is a finite-dimensional unipotent algebraic group. We use $U_n(\Qp)$ in continuous cohomology and suppress the coefficient field in the notation. Paths are taken from $b$ to the point in question, with a right action by loops based at $b$. Pushout to $U_n$ gives a torsor $P_n(x)$ for each rational or local point $x$. This is the unipotent Albanese construction of Kim \cite{Kim05,Kim09}.

If $G$ acts on a right torsor $P$ compatibly with its action on a group $V$, a choice $u\in P$ gives the cocycle
\[
 \sigma u=u a_\sigma,\qquad
 a_{\sigma\tau}=a_\sigma\,\sigma(a_\tau).
\]
Replacing $u$ by $uh$ gives $h^{-1}a_\sigma\sigma(h)$. Thus the neutral class means precisely that some point of the torsor is fixed by $G$. In our setting one can choose a point before imposing invariance, either by using a geometric \'etale path before pushout or by successive extensions of vector groups.

\begin{lemma}\label{lem:path}
The classes of $P_n(x)$ and $P_n(y)$ agree over a field $K$ if and only if there is a $G_K$-invariant unipotent path from $x$ to $y$ at depth $n$. This criterion is independent of the common base point.
\end{lemma}
\begin{proof}
An equivariant isomorphism of right torsors $\psi:P_n(x)\to P_n(y)$ gives the path $\psi(u)u^{-1}$. Changing $u$ to $uh$ has no effect. Equivariance makes the path invariant. Conversely, composition with an invariant path defines an equivariant isomorphism. This argument uses the groupoid of paths. The lower central quotients make sense throughout the groupoid because base change by a path carries the lower central series to the corresponding series at the other endpoint.
\end{proof}

Write $j_{v,n}$ for the local Kummer map defined by $P_n$ over $\Q_v$. It is defined on all of $X(\Q_v)$, even when one subsequently restricts its domain. We use $j_n$ for the global class of a rational point. It is initially a class for $G_{\Q}$.

\subsection{The actual-image convention}

Choose a finite set $T$ of finite primes containing $p$ and the primes of bad reduction of the compactification or boundary. Write $G_{\Q,T}$ for the Galois group of the maximal extension of $\Q$ unramified outside $T$ at finite places. We use the following good-reduction inputs from the unipotent Selmer formalism.
\begin{enumerate}
\item The action on $U_n$ factors through $G_{\Q,T}$. Global integral points give $G_{\Q,T}$-equivariant path torsors.
\item At $p$, for a good model and integral base point, the torsor attached to an integral local point is crystalline.
\end{enumerate}
See \cite[\S\S2.2--2.4]{BDCKW} and \cite[\S2]{Kim09}. Whenever a global class is supplied by a rational point with a bad denominator, we will justify its descent separately.

Define $\SSel_{n,p}(\XX)$ to be the set
\begin{equation}\label{eq:seldefinition}
 \left\{\xi\in H^1(G_{\Q,T},U_n):
 \begin{array}{l}
 \Loc_p\xi\ \text{is crystalline},\\
 \Loc_\ell\xi\in j_{\ell,n}(\XX(\Zl))\quad(\ell\ne p)
 \end{array}\right\}.
\end{equation}
The locus used here is
\begin{equation}\label{eq:locus}
 L_{n,p}(\XX)=
 \{z\in\XX(\Zp): j_{p,n}(z)=\Loc_p\xi
                  \text{ for some }\xi\in\SSel_{n,p}(\XX)\}.
\end{equation}
The maps in this formula are maps of sets of $\Qp$-points. This is the form of the test we will prove both upper and lower bounds for. For the relation to closed images see Section~\ref{sec:images}. Equation~\eqref{eq:locus} uses one global class. The local points representing that class in \eqref{eq:seldefinition} may vary with $\ell$.

The integral points embed in each $L_{n,p}(\XX)$ using the inclusion $\Q\subset\Qp$. Projection of torsors from depth $n+1$ to $n$ proves
\begin{equation}\label{eq:nest}
 \XX(\Z)\subseteq L_{n+1,p}(\XX)
 \subseteq L_{n,p}(\XX)\subseteq \XX(\Zp).
\end{equation}
The crystalline condition is automatic on a class witnessing a specified $z$ in \eqref{eq:locus}. This observation lets us carry out the upper bounds using ordinary Galois cohomology.

\begin{lemma}[Descent outside a finite set]\label{lem:descent}
Let a topological group $G$ act continuously on a group $V$, and let $N$ be the closed normal subgroup generated by a collection of subgroups $I$ acting trivially on $V$. Assume $V$ is Hausdorff. If a continuous cocycle has neutral class on each $I$, it factors through $G/N$. Inflation on $H^1$ is injective.
\end{lemma}
\begin{proof}
On an $I$ acting trivially, a coboundary takes the constant value $1$. Thus $a_i=1$ for $i\in I$. For $g\in G$ the cocycle relation gives
\[
 a_{gig^{-1}}=a_g\,g(a_i)\,gi(a_{g^{-1}})
             =a_g\,g(a_{g^{-1}})=1 .
\]
The subset on which a cocycle takes value $1$ is a closed subgroup, so it contains $N$. The cocycle descends continuously for the quotient topology. If two inflated cocycles are equivalent, the same change of representative works downstairs.
\end{proof}

For application one takes the inertia groups outside $T$. The lemma also proves invariance under enlarging $T$ once the local integral image outside $T$ is known to be trivial. The latter assertion holds at primes of good reduction away from $p$ \cite[Remark 2.6]{BDCKW}. We will prove a stronger assertion for punctured lines.

\subsection{The full refined locus}\label{sec:images}

Betts, Kumpitsch and L\"udtke \cite[Definition 2.16]{BKL} define a refined Selmer scheme using the Zariski closures of the local images at \emph{all} finite places, including $p$. Their refined locus uses the scheme-theoretic image of localization. For $S=\varnothing$ they take integral local points at all places. Their definition of regular model \cite[Definition 1.5]{BKL} allows a horizontal divisor in a flat proper regular scheme. In particular the cubic in \eqref{eq:opening} is covered. We record the direction of comparison that we will use.

\begin{proposition}\label{prop:full}
Suppose $x\in X(\Q)$ lies in $\XX(\Zp)$. Suppose that for each $\ell\ne p$ there is $y_\ell\in\XX(\Zl)$ with
\[
 j_{\ell,n}(x)=j_{\ell,n}(y_\ell)
 \qquad\text{for every }n\ge1.
\]
Then $x$ lies in the full refined locus of \cite[Definition 2.16]{BKL} with $S=\varnothing$.
\end{proposition}
\begin{proof}
At each $\ell$, a path between the two points fixed at each depth exists by Lemma~\ref{lem:path}. To pass to a single invariant path one must check compatibility. For fixed $n$ the set of invariant paths, if nonempty, is a translate of the group of invariant loops. In exponential coordinates the latter is the exponential of a linear fixed space. The projection from a larger depth acts on the loop groups by the exponential of a linear map. It follows that the images at depth $n$ of the invariant paths at depths $m\ge n$ are nested nonempty cosets of subgroups given by linear Lie subspaces. Their dimensions stabilize, and nested such cosets of equal dimension coincide.

Take the eventual image at each depth. Projection of one eventual image onto its predecessor is surjective, by choosing a depth large enough for both to have stabilized. Successively choosing lifts gives a compatible path, invariant under the local group. This works separately at each $\ell$. At $p$ take $x$ itself. The actual full path torsor of $x$ over $\Q$ now furnishes a global point of the refined Selmer scheme with the prescribed localization. Its image belongs in particular to the scheme-theoretic image.
\end{proof}

The proof uses one rational path torsor from the start. It allows an application to the full refined conjecture without assuming that unrelated global Selmer witnesses in different quotients can be lifted compatibly.

\section{What the local map sees on a punctured line}\label{sec:local}

Let $K$ be a finite extension of $\Ql$, where $\ell\ne p$. Let
\[
 X=\PP^1_K\setminus\{\alpha_1,\dots,\alpha_d\},
 \qquad b=\infty ,
\]
where the distinct finite punctures form a $G_K$-stable set. At first we need no integral model. We normalize valuations on finite extensions of $K$ by the valuation of a uniformizer of $K$.

The following result will allow us to use the same local calculation under good reduction, collisions of punctures, and ramification in the splitting field.

\begin{theorem}\label{thm:local}
For every $n\ge1$ the natural map
\[
 H^1(G_K,U_n)\longrightarrow H^1(G_K,U_1)
\]
is injective. For $x,y\in X(K)$ choose homogeneous representatives and put
\[
 r_{ij}([A:B])=\frac{A-B\alpha_i}{A-B\alpha_j}.
\]
The following three conditions are equivalent:
\begin{enumerate}
\item $j_{K,n}(x)=j_{K,n}(y)$ for some $n\ge1$.
\item $v(r_{ij}(x))=v(r_{ij}(y))$ for every $i,j$.
\item $j_{K,n}(x)=j_{K,n}(y)$ for every $n\ge1$.
\end{enumerate}
In the second condition any finite splitting field may be used.
\end{theorem}

The result concerns equality in cohomology over the ground field. The ratios are evaluated over a splitting field, but no descent of a chosen path is required to compare their valuations. The proof first considers the abelian quotient and then uses a vanishing for each higher central layer.

\subsection{Kummer coordinates}

We recall the local and global versions of the Kummer calculation. For a field $E$ of characteristic zero the exact sequence of $p^a$-th powers on $\overline E^\times$, together with Hilbert's Theorem~90, gives
\[
 E^\times/E^{\times p^a}\simeq H^1(G_E,\mu_{p^a}).
\]
For a local field we take inverse limits and invert $p$. We denote the resulting map by
\[
 \kappa_E:E^\times\longrightarrow H^1(G_E,\Qp(1)).
\]
The inverse-limit identification in degree one follows directly by choosing compatible cocycle representatives. For surjectivity, at each stage correct the next representative by lifting a coboundary under $\mu_{p^{a+1}}\to\mu_{p^a}$. For injectivity the nonempty finite sets of trivializations at all finite levels have a compatible element by compactness. Inverting $p$ gives the claimed coefficients since a continuous cocycle on a profinite group has bounded image in a finite-dimensional $p$-adic vector space. See also the accounts of Galois cohomology and Kummer theory in \cite{MilneCFT}.

\begin{lemma}\label{lem:kummer}
Let $E$ be a finite extension of $\Q_v$.
\begin{enumerate}
\item If $v\ne p$, the valuation induces an isomorphism
$H^1(G_E,\Qp(1))\simeq\Qp$, under which $\kappa_E(w)$ corresponds to $v_E(w)$, up to the chosen normalization.
\item If $v=p$, the kernel of $\kappa_E$ is the torsion subgroup of $E^\times$. On units, equality of two classes is equivalent to equality of their $p$-adic logarithms.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose a uniformizer. The resulting factor $\Z$ in $E^\times$ contributes $\Zp$ after pro-$p$ completion and $\Qp$ after tensoring. The group of units has a finite residue quotient, and its group of principal units is pro-$v$. For $v\ne p$ raising principal units to the $p$-th power is an automorphism by Hensel's lemma. Only a finite torsion contribution can remain in the completion of the units.

For $v=p$ the logarithm and exponential identify a sufficiently deep principal-unit subgroup with an additive ideal of $\OO_E$. Indeed on elements of valuation greater than $1/(p-1)$ in the normalization $v(p)=1$, both series have their usual convergent inverse identities. This additive ideal is free of finite rank over $\Zp$ and embeds in its rationalization. The subgroup has finite index in the units. Thus a unit in the kernel has a positive power equal to $1$, and the converse follows by tensoring with $\Qp$. Define the logarithm of any unit by taking a suitable positive power in that subgroup and dividing by the exponent. The same argument identifies its kernel.
\end{proof}

In particular the notation $E^\times\otimes_{\Z}\Qp$ without completion would be inappropriate as a description of the local source. For a finitely generated global group of units we will instead use the ordinary tensor product.

\begin{lemma}\label{lem:ratio}
Over any finite extension $K'$ splitting the punctures, the ratios $r_{id}$, $1\le i<d$, give a $G_{K'}$-equivariant isomorphism
\[
 U_1\simeq \Qp(1)^{d-1}.
\]
Under this isomorphism the localization of a path to $x$ has coordinates $\kappa_{K'}(r_{id}(x))$. The same assertions hold over number fields with split punctures, using the corresponding absolute Galois groups.
\end{lemma}
\begin{proof}
Over an algebraic closure, divisors of invertible regular functions modulo constants form the whole degree-zero group of divisors on the punctures. Indeed a divisor of degree zero on the projective line is principal, and the functions $r_{id}$ realize the basis $[\alpha_i]-[\alpha_d]$. The geometric Picard group of the open curve vanishes by restriction from $\PP^1$, since a puncture already has degree one over the algebraic closure. The \'etale Kummer sequence \cite[Tag 03PK]{Stacks} therefore identifies the first geometric cohomology with $\mu_{p^a}$ coefficients with the indicated free group of divisors modulo $p^a$. Passing to the limit and dualizing gives the claimed abelianization. Here one uses the description of degree-one \'etale cohomology by continuous characters of the fundamental group, or directly the universal property of abelian unipotent completion.

For the torsor assertion, use the finite \'etale cover $w^{p^a}=r_{id}$. The root $1$ at $\infty$ is carried by a path to a root $w_x$ over $x$. The loop obtained by comparing the path and its Galois translate acts by $\sigma(w_x)/w_x$. These are precisely the finite Kummer cocycles. Passing to the limit proves the formula. In particular, a ratio $r_{ij}=r_{id}/r_{jd}$ gives the difference of the two classes in additive notation.
\end{proof}

The geometric computation of these characters is also the elementary root-comparison argument used in discussions of marked lines. The only choices are the lifts of the roots, which change the cocycles by coboundaries.

\subsection{The higher central layers}

Write $W_j'=U^j/U^{j+1}$. The prime on this notation distinguishes the lower central grading from the weight filtration used in Section~\ref{sec:positive}. Each $W_j'$ is a vector group, central in $U_j$. There is a natural surjection
\begin{equation}\label{eq:bracket}
 U_1^{\otimes j}\twoheadrightarrow W_j'
\end{equation}
of $G_K$-representations. Indeed one may use the Lie algebra and the iterated bracket, nested to the right. The definition of the lower central series shows that these brackets span the quotient. Replacing an input by an element of the derived Lie algebra changes the bracket by terms one step deeper. Thus the bracket factors through the tensor product displayed. The characteristic-zero correspondence between unipotent groups and nilpotent Lie algebras at each finite level gives the asserted statement for the groups.

\begin{lemma}\label{lem:vanish}
If $j\ge2$ then $H^1(G_K,W_j')=0$.
\end{lemma}
\begin{proof}
Take a finite Galois extension $K'/K$ splitting the punctures. Restriction on degree-one vector-space cohomology is injective, since corestriction composed with restriction is multiplication by $[K':K]$. Equivalently one can kill the cocycle on $G_{K'}$ and then average the residual finite group cocycle in the invariant vector space. By Lemma~\ref{lem:ratio} and \eqref{eq:bracket}, $W_j'$ restricted to $G_{K'}$ is a sum of copies of $\Qp(j)$. The assertion about the quotient follows because Galois acts by a single scalar character on the tensor power.

For completeness, let $Q$ be the residue cardinality of $K'$ and let $\phi$ be an arithmetic Frobenius lift. On $\Qp(j)$ inertia acts trivially and $\phi$ acts by $Q^j$. The restriction of a cocycle $a$ to inertia is therefore a homomorphism. It kills wild inertia, since any compact subgroup of the additive group of $\Qp$ is pro-$p$, whereas wild inertia is pro-$\ell$.

On tame inertia, Frobenius conjugation is the $Q$-power map. To see the direction of the power, choose compatible prime-to-$\ell$ roots of a uniformizer over the maximal unramified extension. Tame inertia multiplies each such root by a root of unity, and arithmetic Frobenius raises that multiplier to its $Q$-th power. This gives the asserted conjugation law in the tame quotient, independently of the chosen lift. This description uses the usual structure of tamely ramified extensions of local fields \cite{SerreLF}.

It follows that for $\tau$ in inertia
\[
 Q\,a(\tau)=a(\phi\tau\phi^{-1})=Q^j a(\tau).
\]
The last equality follows from the cocycle relation, since inertia acts trivially on the coefficients. As $Q^j-Q\ne0$, the inertia restriction vanishes. The descended unramified cocycle is a coboundary: subtract one chosen using $a(\phi)/(Q^j-1)$ to kill the value on $\phi$, and use density of the powers of Frobenius. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Suppose two cocycles in $U_j$ agree up to equivalence after projection to $U_{j-1}$. Lift a change of representative from the quotient to $U_j(\Qp)$, possible by the exponential coordinates of a unipotent group. The projected cocycles now agree exactly. Their quotient has values in $W_j'$, and is an ordinary cocycle there by centrality. Lemma~\ref{lem:vanish} makes it a coboundary when $j\ge2$. Adjusting by this central coboundary identifies the classes. Iteration proves the injection.

For the comparison of two points it remains to compare depth one. Restriction to $K'$ is injective at that level. Lemmas~\ref{lem:kummer} and \ref{lem:ratio} identify equality with the valuation tests in the statement. The criterion using all pairs is equivalent to the one with $j=d$ fixed.
\end{proof}

\subsection{The local integral image}

Assume now that the boundary is integral in the coordinate $t$, in the sense that the $\alpha_i$ are integral over $\OO_K$. For a primitive pair the numbers $A-B\alpha_i$ all have nonnegative valuation. The product is the boundary form, so all these valuations vanish for an integral point. It follows that
\begin{equation}\label{eq:localneutral}
 j_{K,n}(\XX(\OO_K))=\{1\}\qquad(n\ge1).
\end{equation}
Here $1$ denotes the neutral class, represented by $\infty$. In the other direction the inverse image of this class consists of the points for which the valuations are all equal. Their common value can be positive.

Thus we must distinguish the zero vector of contacts from its image modulo the common diagonal. More precisely, writing $\mathbf 1=(1,\ldots,1)$, the map
\[
 X(K)\longrightarrow \Q^d/\Q\mathbf1,\qquad
 [A:B]\longmapsto [(v(A-B\alpha_i))_i]
\]
has exactly the fibres of every local $j_{K,n}$. Scaling the representative adds a diagonal vector. This formula also explains why passing from one residue disc to another need not change the class, even though the integral structure in those discs can be very different. Kim and Tamagawa \cite[Theorem 0.1]{KT} give a same-reduction vanishing statement in a broad setting. The explicit description here treats arbitrary pairs on a punctured line.

\section{Rational points as global witnesses}\label{sec:rational}

Return to the ground field $\Q$, a monic squarefree polynomial $f$ of degree $d\ge3$, and its homogenization $F$. In the definition of $\mathcal P$ by \eqref{eq:openingtest} we may choose any splitting field and any place above each rational prime. The punctures are permuted under a change of place, and all the equalities are imposed together.

\begin{proposition}\label{prop:globaltest}
Fix an admissible $p$ and $x\in X(\Q)$. The following are equivalent:
\begin{enumerate}
\item $x\in\mathcal P$.
\item $x\in\XX(\Zp)$ and $j_n(x)$ descends to a class in $\SSel_{n,p}(\XX)$ for some $n\ge1$.
\item For every admissible $p'$ one has $x\in\XX(\Z_{p'})$, and the full path of $x$ supplies witnesses in all lower central quotients for $p'$.
\end{enumerate}
Moreover, every point of $\mathcal P$ belongs to the full refined locus at every admissible prime.
\end{proposition}
\begin{proof}
Write $x=[A:B]$ in primitive coordinates. Suppose $x\in\mathcal P$. If the common valuation at a prime $\ell$ is positive, then $B$ is a unit there. Otherwise $A$ would be a unit and all the differences would be units. Since $B$ is a unit, every $\alpha_i$ now reduces to $A/B$. In particular this cannot happen at a good prime.

It follows that $x$ is integral at $p'$ for any admissible $p'$. There its path is crystalline. At every other prime \eqref{eq:localneutral} and Theorem~\ref{thm:local}, applied with coefficient prime $p'$, identify the local class of $x$ with that of $\infty$ in every quotient. At a prime outside $T$ the action on $U_n$ is unramified, so Lemma~\ref{lem:descent} gives the required descent of the actual global class in each degree. These descents are compatible by injectivity of inflation. Proposition~\ref{prop:full} gives the assertion about the refined locus.

The third condition implies the second. Conversely the second gives equal valuations at each $\ell\ne p$ by Theorem~\ref{thm:local}. At $p$ itself all valuations are zero by integrality. Thus the first condition follows.
\end{proof}

\subsection{A finite set of possible form values}

Put
\[
 R=\{\ell:\ \ol f(t)=(t-a)^d\text{ for some }a\in\F_\ell\},
 \qquad \Delta=\Disc(f).
\]
This is exactly the set of primes with a single geometric reduction of the punctures. Indeed a unique geometric reduction is fixed by the residue Galois group and hence rational over $\F_\ell$. As $d\ge2$, $R$ is contained in the set of prime divisors of the nonzero integer $\Delta$.

\begin{lemma}\label{lem:boundnorm}
For any $x=[A:B]\in\mathcal P$ and any $\ell$, set
$h_\ell=v_\ell(F(A,B))$. Then
\[
 h_\ell=0\quad(\ell\notin R),\qquad
 0\le (d-1)h_\ell\le v_\ell(\Delta).
\]
In particular $F(A,B)^{d-1}$ divides $\Delta$.
\end{lemma}
\begin{proof}
Only the case $h_\ell>0$ needs proof. By Proposition~\ref{prop:globaltest} and its proof, $\ell\in R$ and $B$ is a unit. The common valuation of all $A-B\alpha_i$ is $h_\ell/d$, by multiplication. Thus
\[
 v_\ell(\alpha_i-\alpha_j)\ge h_\ell/d\qquad(i\ne j).
\]
There are $d(d-1)/2$ squared differences in the discriminant, proving the estimate.
\end{proof}

The bound is a necessary condition on a single integer. There is also an exact test in terms of integral polynomial coefficients, with no choice of splitting field. Define the integers $b_j=b_j(A,B)$ by
\[
 F(A+U,B)=\sum_{j=0}^d b_j U^j .
\]
Thus $b_0=F(A,B)\ne0$ and $b_d=1$.

\begin{proposition}\label{prop:coefficient}
A primitive point $[A:B]$ off the boundary belongs to $\mathcal P$ if and only if
\begin{equation}\label{eq:coefficient}
 b_0^{d-j}\mid b_j^d\qquad(1\le j<d).
\end{equation}
\end{proposition}
\begin{proof}
The roots of the displayed polynomial in $U$ are the numbers $B\alpha_i-A$. If they have common valuation $h/d$ at a prime with $h=v_\ell(b_0)$, the expression for $b_j$ as a sum of products of $d-j$ roots gives $d v_\ell(b_j)\ge(d-j)h$. This is the local divisibility assertion.

Conversely, choose $\theta$ in a finite extension with $\theta^d=b_0$. The monic polynomial
\[
 b_0^{-1} F(A+\theta U,B)
\]
has integral coefficients at all primes above $\ell$ by \eqref{eq:coefficient}, and its constant term is $1$. Each root is an algebraic unit locally, since all roots are integral and their product is a unit. Hence all roots before the substitution have valuation $h/d$. This proof includes a repeated-root polynomial when $B=0$.
\end{proof}

The two assertions have different uses. The discriminant gives an a priori list of form values independent of the point. The divisibilities decide which solutions at a given value pass the path test. For regular boundaries every permitted value has a simpler description.

\subsection{Regular boundaries}\label{sec:regular}

Regularity in this subsection means that the scheme $\DD=V(F)$ itself is regular. The ambient surface $\PP^1_{\Z}$ is already regular. The map $\DD\to\Spec\Z$ can still be ramified.

\begin{lemma}\label{lem:eisen}
Assume $\DD$ is regular and $\ell\in R$. For every lift $a\in\Z_\ell$ of the common reduction the polynomial $f(a+U)$ is Eisenstein at $\ell$. In particular
\[
 v_\ell(a-\alpha_i)=1/d\qquad(1\le i\le d).
\]
\end{lemma}
\begin{proof}
All coefficients below the leading one are divisible by $\ell$. The ambient regular local ring at $(\ell,t-a)$ after base change to $\Z_\ell$ has maximal ideal generated by $\ell$ and $U=t-a$. If $f(a)$ were in $\ell^2\Z_\ell$, then $f(a+U)$ would be in the square of that ideal, because $d\ge2$. The quotient would have embedding dimension two and dimension one. This contradicts regularity. One can check regularity here first with an integral lift $a_0$ in the original local ring, since completion at this point yields the same power series ring $\Z_\ell[[t-a_0]]$. Changing the lift by $\ell u$ changes the constant coefficient by a multiple of $\ell^2$, as $f'(a_0)\equiv0\bmod\ell$.

Thus the constant coefficient has valuation one. Each root of $f(a+U)$ has positive valuation by reduction. At a root all nonconstant terms below degree $d$ have valuation strictly greater than one. The leading term must balance the constant, giving the assertion.
\end{proof}

\begin{proposition}\label{prop:regular}
If $\DD$ is regular then a primitive pair off the boundary belongs to $\mathcal P$ if and only if
\begin{equation}\label{eq:thuelist}
 F(A,B)=\pm\prod_{\ell\in J}\ell
 \quad\text{for a subset }J\subseteq R.
\end{equation}
For a solution the set $J$ is precisely the set of primes of failure of integrality.
\end{proposition}
\begin{proof}
If $x\in\mathcal P$, any prime dividing $F(A,B)$ lies in $R$. At such a prime $B$ is a unit and $a=A/B$ lifts the common reduction. Lemma~\ref{lem:eisen} gives valuation $1/d$ for each factor and hence $1$ for the product.

Conversely, suppose \eqref{eq:thuelist} holds. At primes outside $J$ the form is a unit, so each factor is a unit. At primes in $J$ divisibility forces $B$ to be a unit, since the coefficient of $T^d$ is $1$. The reduction of $A/B$ is the unique root of $\ol f$. Apply Lemma~\ref{lem:eisen} again. This proves \eqref{eq:openingtest}. The final assertion follows from \eqref{eq:primitive}.
\end{proof}

A prime of $R$ forces $f$ irreducible over $\Ql$ by Eisenstein, hence irreducible over $\Q$. Therefore if the regular boundary is reducible, $R$ is empty. More generally if the punctures never have just one reduction, then $\mathcal P=\XX(\Z)$ without any assumption of regularity.

\begin{remark}\label{rem:effectiveform}
Equations \eqref{eq:thuelist} are a finite list of binary form equations. For irreducible $f$ of degree at least three they are Thue equations. Finiteness of their integral solutions follows from the classical theorem of Thue \cite{Thue}. A finiteness argument that does not require irreducibility follows from the bound of Lemma~\ref{lem:boundnorm}. In a fixed splitting field choose three distinct roots. Each $A-B\alpha_i$ is a unit outside the finite set above $\Delta$. The identity
\[
 (\alpha_2-\alpha_3)(A-B\alpha_1)
 +(\alpha_3-\alpha_1)(A-B\alpha_2)
 =(\alpha_2-\alpha_1)(A-B\alpha_3)
\]
gives an $S$-unit equation on division by its right hand side. The root differences are also units outside this set. The first summand after division is a nonconstant fractional linear function of $[A:B]$. Finiteness for the $S$-unit equation \cite{Evertse} therefore implies finiteness of $\mathcal P$. These finiteness arguments concern rational paths alone.
\end{remark}

\section{Coordinates, discriminants and finite torsors}\label{sec:transforms}

There are three natural questions about the failure of the integral test. Can a choice of coordinate remove the failure while preserving the base point as an integral section? Can minimization of a discriminant rule it out? Would the same local failure occur for the profinite Kummer map? We give independent criteria for these questions.

\subsection{Making two points integral at once}

In this subsection we may start with any Galois-stable set of distinct finite algebraic numbers $\alpha_i$. They need not be algebraic integers. We let a rational projective transformation act both on the points and on the punctures, and we take the reduced closure of the transformed punctures in $\PP^1_{\Z}$.

\begin{theorem}\label{thm:simul}
Let $x\in\Q$ be distinct from all the punctures. There is a rational projective transformation making $x$ and $\infty$ simultaneously integral on the corresponding open model if and only if, at every prime $\ell$,
\[
 v_\ell(\alpha_i-x)=n_\ell\qquad\text{for all }i
 \quad\text{with } n_\ell\in\Z.
\]
The normalization here is $v_\ell(\ell)=1$.
\end{theorem}
\begin{proof}
Suppose such a transformation exists. The image of $\infty$ can be returned to $\infty$ by an integral unimodular substitution. This operation preserves integrality since it is an automorphism of the ambient integral projective line and carries reduced closures to reduced closures. The composite transformation has the form
\[
 t\longmapsto at+c,\qquad a\in\Q^\times,\quad c\in\Q .
\]
Write $\beta_i=a\alpha_i+c$ and $y=ax+c$. Integrality of $\infty$ implies that every $\beta_i$ is an algebraic integer. At a fixed prime $\ell$ there are two cases. If $y\in\Z_\ell$, then integrality on the open requires $\beta_i-y$ to be a unit for all $i$. If $v_\ell(y)<0$, then $v_\ell(\beta_i-y)=v_\ell(y)$ for all $i$ by the ultrametric inequality. Subtraction of $v_\ell(a)$ in either case gives a common integer.

Conversely, the specified integers $n_\ell$ vanish almost everywhere. Put $u=\prod_\ell\ell^{n_\ell}\in\Q^\times$. Under the transformation $t\mapsto(t-x)/u$ all punctures become algebraic units. Their monic polynomial has integral coefficients and constant term $\pm1$, and its zero divisor avoids both $0$ and $\infty$.
\end{proof}

In primitive coordinates $x=A/B$ with $B\ne0$ the common value in Theorem~\ref{thm:simul} differs from the common contact by $-v_\ell(B)$. Hence, on an integral model, a point of $\mathcal P$ can be made integral with $\infty$ precisely when its common contact is an integer everywhere. For the regular case of Proposition~\ref{prop:regular}, every nonzero common contact equals $1/d$. This proves the remaining assertion of Theorem~B.

There is another way to state the criterion which uses no affine coordinate. For two distinct rational points $x,y$ of the punctured line choose a fractional linear function $u$ with divisor $[x]-[y]$. The only freedom is $u\mapsto a u$ with $a\in\Q^\times$. A coordinate in which both are integral exists exactly when the valuations $v_\ell(u(\alpha_i))$ are equal integers at each prime. Indeed we may first send $y$ to $\infty$ and apply the preceding theorem. Equality without the integer requirement is precisely equality of the two local unipotent classes at primes different from the coefficient prime, by applying Theorem~\ref{thm:local} after that coordinate change.

\subsection{The primitive discriminant}

For a rational binary form, a primitive representative is obtained by clearing denominators and dividing by the greatest common divisor of the coefficients. This fixes the form up to sign. For degree $d$ we use the discriminant convention
\[
 \Disc\left(\prod_{i=1}^d(a_iT+b_iZ)\right)
   =\prod_{1\le i<j\le d}(a_i b_j-a_j b_i)^2 .
\]
This formula includes a scalar factor by absorbing it into any one linear form. It is independent of the resulting choice. A substitution of determinant $\delta$ multiplies the discriminant by $\delta^{d(d-1)}$, and multiplication of the form by $u$ multiplies it by $u^{2(d-1)}$.

\begin{theorem}\label{thm:disc}
Let $H\in\Z[T,Z]$ be a primitive binary form of degree $d\ge3$ with nonzero discriminant and regular horizontal zero divisor. Let $M$ be an integral two-by-two matrix of nonzero determinant with relatively prime entries, and let $H_M$ be the primitive representative of $H\circ M$. At every prime $\ell$,
\begin{equation}\label{eq:deltagrowth}
 v_\ell(\Disc(H_M))-v_\ell(\Disc(H))
 \ge (d-1)(d-2)v_\ell(\det M).
\end{equation}
In particular the initial binary form is a unique minimum of absolute primitive discriminant up to integral projective changes and sign.
\end{theorem}
\begin{proof}
Work over $\Z_\ell$ and put $r=v_\ell(\det M)$. An invertible integral substitution preserves the content ideal, since it gives containment in one direction and its inverse gives the reverse containment. By the elementary divisor theorem and primitivity of the entries, $M$ is a product of two invertible integral matrices with $\operatorname{diag}(1,\ell^r)$ between them. The first invertible substitution on the form preserves regularity and the last preserves content. We are thus reduced to the substitution $Z\mapsto\ell^r Z$ in a form
\[
 c_0T^d+c_1T^{d-1}Z+\cdots+c_d Z^d
\]
whose zero divisor is regular.

The case $r=0$ gives no change. Suppose $r\ge1$. If $c_0$ is a unit the new content has valuation zero. If $c_1$ is a unit its valuation is at most $r$. In the remaining case $c_0,c_1\in\ell\Z_\ell$ the special point $[1:0]$ is on the divisor. Regularity forces $c_0\notin\ell^2\Z_\ell$, since otherwise the local equation would be in the square of $(\ell,Z/T)$. This criterion is unchanged by completion or an integral change of coordinates. Thus the content valuation $h$ is at most $1$ in this last case. We have proved $h\le r$.

After removing the content, the change in valuation is
\[
 d(d-1)r-2(d-1)h\ge(d-1)(d-2)r .
\]
This proves \eqref{eq:deltagrowth}. Every rational projective substitution admits a primitive integral representative $M$. If $|\det M|>1$, at least one of the local inequalities gives strict increase and none gives decrease. If $|\det M|=1$ the discriminant is unchanged. This proves the minimizing assertion.
\end{proof}

The role of regularity is concrete. It controls how much of the determinant contribution one can remove by rescaling the equation. Neither a preferred section nor an affine monic coordinate is assumed in Theorem~\ref{thm:disc}. The transformation can move the base point and may send a puncture to infinity.

\subsection{What a finite Kummer cover retains}\label{sec:finite}

Let $K/\Ql$ be finite. Choose a finite extension $E/K$ splitting the punctures. For each $N\ge1$ consider the covers over $E$
\begin{equation}\label{eq:finitecovers}
 w^N=r_{ij}(t).
\end{equation}
They are finite \'etale on the generic open curve. A path between $x$ and $y$ invariant for the full profinite groupoid would induce, after restriction to $G_E$, equal Kummer classes in $E^\times/E^{\times N}$ for $r_{ij}(x)$ and $r_{ij}(y)$ at every $N$.

\begin{proposition}\label{prop:finite}
For a line with at least two punctures the local path classes in the full profinite groupoid distinguish all $K$-points. More precisely, if $x\ne y$ one ratio and a finite power cover over a splitting field suffice to rule out an invariant profinite path between them.
\end{proposition}
\begin{proof}
A ratio of two distinct punctures is a fractional linear coordinate, so $u=r_{ij}(x)/r_{ij}(y)$ differs from $1$. If $v_E(u)\ne0$, its valuation in the normalization $v_E(E^\times)=\Z$ is not divisible by some $N$. If $u$ is a unit, choose $k$ so large that its image modulo $1+\mathfrak m_E^k$ is nontrivial. Take $N$ to be the exponent of the finite group $\OO_E^\times/(1+\mathfrak m_E^k)$. A possible $N$-th root of $u$ would be a unit, which gives a contradiction in the finite group. This proves the claim using \eqref{eq:finitecovers}.
\end{proof}

We record a stronger uniform separation from the whole integral image in a tame case. Suppose $f$ is Eisenstein of degree $d\ge2$ after a translation $t\mapsto t+a$ over $\Z_\ell$, with $\ell\nmid d$. Let $E$ split the roots, and let $q_E$ be the cardinality of its residue field. Write $\gamma_i=\alpha_i-a$ for the translated roots. Each has valuation $1/d$. In the polynomial
\[
 \gamma_1^{-d} f(a+\gamma_1 U)
\]
the leading coefficient is $1$, the intermediate coefficients have positive valuation, and the constant term is a unit reducing to $-1$, since $U=1$ is a root. The reduction is $U^d-1$, which has distinct roots. Thus $\gamma_i/\gamma_j$ has reduction different from $1$ whenever $i\ne j$.

For the point $a$, the ratio $r_{ij}(a)$ has precisely that reduction. For every integral point $y$, in contrast, the two linear factors in $r_{ij}(y)$ are units with equal reduction. It follows that $N=q_E-1$ in \eqref{eq:finitecovers} separates the point $a$ from \emph{all} integral points in this local test. The same holds for any other lift of the common reduction, since changing $a$ by a multiple of $\ell$ preserves the residue ratios. Nevertheless all the $\Qp$-unipotent images agree for $p\ne\ell$ by Theorem~\ref{thm:local}. This explains directly why the counterexample does not furnish a counterexample to a profinite section statement.

\section{The first locus as a test with global units}\label{sec:abelian}

We now pass from rational points supplying their own paths to arbitrary points in $\XX(\Zp)$. The upper bounds require a description of what an arbitrary global class can do at depth one. We give the argument on a splitting field and descend it, retaining the fields of the individual punctures.

\subsection{Galois cohomology and units}

For a number field $E$ write
\[
 \mathcal E(E)=\OO_E^\times\otimes_{\Z}\Qp .
\]
We use additive notation in this vector space, writing $[u]$ for the class of a unit. For a finite set $T_E$ of finite places containing the primes over $p$ write $\OO_{E,T_E}$ for the ring of $T_E$-integers. The group of the maximal extension unramified outside $T_E$ at finite places is denoted $G_{E,T_E}$.

\begin{lemma}\label{lem:globalunits}
There is a natural isomorphism
\begin{equation}\label{eq:kummerglobal}
 H^1(G_{E,T_E},\Qp(1))
 \simeq \OO_{E,T_E}^\times\otimes_{\Z}\Qp .
\end{equation}
The subspace with all local valuations zero at places in $T_E$ is $\mathcal E(E)$.
\end{lemma}
\begin{proof}
At level $p^a$ the Kummer sequence gives an exact sequence
\[
 0\longrightarrow
 \OO_{E,T_E}^\times/(\OO_{E,T_E}^\times)^{p^a}
 \longrightarrow H^1(G_{E,T_E},\mu_{p^a})
 \longrightarrow \operatorname{Cl}(\OO_{E,T_E})[p^a]
 \longrightarrow0 .
\]
Indeed a finite Kummer class unramified outside $T_E$ has valuation divisible by $p^a$ at every place outside $T_E$. This is also sufficient there, since after division by a $p^a$-th power the element is a unit and the root cover of the unit is \'etale. The divisor outside $T_E$ divided by $p^a$ defines the indicated ideal class. Conversely a representative divisor of a class killed by $p^a$ yields a principal multiple and hence a Kummer class.

The transition on the class group terms is multiplication by $p$, so their inverse limit vanishes by finiteness of the class group. The inverse limit in the middle computes continuous cohomology by the argument of Section~\ref{sec:local}. The group of $T_E$-units is finitely generated, as follows from the unit theorem and the valuation sequence. Its pro-$p$ completion, tensored with $\Qp$, is the tensor product on the right in \eqref{eq:kummerglobal}. The assertions about class groups and units are recalled in \cite{MilneANT}. Finally, finite Kummer theory is compatible with localization, and on global $T_E$-units the common kernel of the valuations in $T_E$ is $\OO_E^\times$. Tensoring this kernel calculation with $\Qp$ is exact.
\end{proof}

\begin{corollary}[Unit test]\label{cor:unit}
Let $u$ be an invertible regular function on $\XX$ with $u(b)=1$. Then
\begin{equation}\label{eq:unit}
 z\in L_{n,p}(\XX)\quad\Longrightarrow\quad
 u(z)\in\mu_{p-1}\subset\Qp^\times .
\end{equation}
More generally, if $u$ is such a function over $\OO_E$ with value $1$ at the base point, its local class at each $w\mid p$ is the localization of one element of $\mathcal E(E)$.
\end{corollary}
\begin{proof}
Project to depth one. A function with the given properties gives a pointed map to $\Gm$ and hence a homomorphism on the abelianized geometric fundamental group. For any extension $E$ under consideration enlarge $T$ to include the ramified primes of $E$ and its Galois closure. Restrict the global witness to $G_E$ and apply this homomorphism. The resulting class lies in the cohomology group of Lemma~\ref{lem:globalunits}, with $T_E$ the places above $T$. At any finite place it is the class of a unit, using the integral local witness over the underlying rational prime and $z$ itself at $p$. The Kummer calculation with roots used in Lemma~\ref{lem:ratio} gives this identification for any $u$.

The global class therefore lies in $\mathcal E(E)$. For $E=\Q$ this space is zero. By Lemma~\ref{lem:kummer}, $u(z)$ is a torsion unit in $\Zp$. For odd $p$ reduction maps the torsion units isomorphically to $\F_p^\times$, giving \eqref{eq:unit}.
\end{proof}

\subsection{An exact logarithmic criterion}

Let $A=\Q[t]/(f)$, let $\alpha$ denote the class of $t$, and put
\[
 A=\prod_{\nu=1}^{r} E_\nu,\qquad
 A_p=A\otimes_{\Q}\Qp,\qquad
 \mathcal E(A)=\bigoplus_{\nu=1}^{r}\mathcal E(E_\nu).
\]
Here $r$ counts irreducible factors, and $\OO_A=\prod_\nu\OO_{E_\nu}$ is the maximal order. The notation $\log_p\mathcal E(A)$ will mean the image of the $\Qp$-linear map
\[
 \mathcal E(A)\longrightarrow A_p
\]
obtained by taking logarithms at all places above $p$. We make no injectivity assumption on this logarithm. In particular no form of Leopoldt's conjecture is used.

At an admissible prime and for $z=[a:b']\in\XX(\Zp)$ in primitive coordinates put
\begin{equation}\label{eq:Vgeneral}
 V(z)=a-b'\alpha\in(\OO_A\otimes\Zp)^\times .
\end{equation}
It is a unit since all factors of its norm have nonnegative valuation and their product is the value of the boundary form. Changing the representative multiplies $V(z)$ by a scalar unit and thus changes the logarithm by an element of $\Qp\cdot1$.

\begin{theorem}\label{thm:logcriterion}
The first locus is exactly
\begin{equation}\label{eq:logcriterion}
 L_{1,p}(\XX)=
 \{z\in\XX(\Zp):\ \log V(z)
           \in\Qp\cdot1+\log_p\mathcal E(A)\}.
\end{equation}
\end{theorem}

\begin{proof}
Let $M$ be a finite Galois splitting field of $f$ and $G=\Gal(M/\Q)$. We may enlarge $T$ to include all primes ramified in $M$. Write $I$ for the set of geometric roots. Over $G_M$ we use all the ratios $r_{ij}$. Their coordinates are subject to
\begin{equation}\label{eq:tri}
 c_{ii}=0,\qquad c_{ij}+c_{jh}=c_{ih}.
\end{equation}
One column gives an independent coordinate system by Lemma~\ref{lem:ratio}. Galois acts by permuting the indices and on the coefficient module. The same description applies on cohomology, since the coordinate system splits the vector group into copies of $\Qp(1)$ over $M$.

Let $\xi$ witness $z$ in the left side of \eqref{eq:logcriterion}. After restriction its coordinates are a family $c_{ij}\in\mathcal E(M)$ satisfying \eqref{eq:tri} and
\[
 \sigma c_{ij}=c_{\sigma i,\sigma j}\qquad(\sigma\in G).
\]
Indeed at a prime over $p$ the ratio of any two components of \eqref{eq:Vgeneral} is a unit. At other primes the local integral witnesses have the same property. Apply Lemma~\ref{lem:globalunits}. Equivalently the ratios extend as units on the base-changed model: an inverse to each denominator on the open is obtained locally from the invertibility of the product of all factors.

Define
\[
 c_i=\frac1d\sum_{j\in I}c_{ij}.
\]
Then $c_{ij}=c_i-c_j$ and $\sigma c_i=c_{\sigma i}$. For the stabilizer $G_i$ of a chosen root the invariant space $\mathcal E(M)^{G_i}$ is the unit space of the field $\Q(\alpha_i)$. For instance the average over $G_i$ sends a unit class to $1/|G_i|$ times the class of its norm, and each such norm is a unit in the smaller field. Conversely inclusion of the smaller field gives invariant classes. Thus the tuple $(c_i)$ is induced by a single $c\in\mathcal E(A)$, one component for each orbit.

Choose an embedding of $M$ into $\overline{\Q}_p$. For each pair the localization of $c_i-c_j$ has logarithm equal to the difference of the corresponding logarithms of $V(z)$. Here the logarithm acts faithfully on rationalized local units, by the proof of Lemma~\ref{lem:kummer}. Therefore under all the embeddings of $A$ the entries of $\log V(z)-\log_p c$ coincide. An element of $A_p$ with this property is a scalar in $\Qp$: its common value is fixed by the local Galois group. This proves necessity.

Conversely suppose \eqref{eq:logcriterion} and choose a vector of units $c$ giving the equation. The induced $c_i$ give a $G$-equivariant family $c_i-c_j$ as above. By the coordinates in Lemma~\ref{lem:ratio} and Lemma~\ref{lem:globalunits} they determine an invariant cohomology class over $M$ for the set $T_M$ of places above $T$. This class descends to $H^1(G_{\Q,T},U_1)$. Indeed the kernel and cokernel of restriction to invariant classes in degree one are controlled by degrees one and two of the finite group $G$ on invariants of $U_1$, and both vanish by averaging over $\Qp$. Here the subgroup corresponding to $M$ is $G_{M,T_M}$ since $T$ includes the ramified primes of $M$.

At any $\ell\ne p$, all the differences of the $c_i$ localize to zero after passage to a splitting field, since they are linear combinations of global units. At $p$ the equality of logarithmic differences gives exactly the Kummer class of $z$ over a completion of $M$. Indeed both sides have zero valuation and logarithm detects equality in rationalized units. Restriction in vector-space cohomology is injective at each local field. Our descended class consequently has trivial localizations away from $p$, and at $p$ has the prescribed integral localization, hence is crystalline. It witnesses $z$ in \eqref{eq:locus}.
\end{proof}

\subsection{Dimension and interpretation}

For a field factor $E_\nu$, let $r_{1,\nu},r_{2,\nu}$ be its numbers of real places and conjugate pairs of complex places. Put $s_2=\sum_\nu r_{2,\nu}$. Then the unit theorem gives
\begin{equation}\label{eq:unitdim}
 \dim_{\Qp}\mathcal E(A)
   =\sum_\nu(r_{1,\nu}+r_{2,\nu}-1)=d-s_2-r.
\end{equation}
The scalar direction in \eqref{eq:logcriterion} is independent of the image of global units, since the trace of a logarithm of such a unit is the logarithm of its rational norm, hence zero. Thus the codimension in $A_p$ of the indicated space is at least $r+s_2-1$.

The dimension $r+s_2-1$ is the genus-zero, $S=\varnothing$ contribution to the first finiteness criterion of Leonhardt, L\"udtke and M\"uller \cite[Theorem A(1)]{LLM}. In this case one can see finiteness directly from the displayed equations when the codimension is positive. Take a nonzero linear form $\lambda$ annihilating the space. In a splitting field write it in component coordinates as $(a_i)$, so $\sum_i a_i=0$. In an affine coordinate on the curve the derivative of $\lambda(\log V(z))$ is
\begin{equation}\label{eq:logderiv}
 \sum_i\frac{a_i}{z-\alpha_i}.
\end{equation}
This rational function is nonzero, as its individual residues recover the coefficients. The derivative formula is independent of scalar trivialization. In the disc at infinity one may use $1/z$ as local parameter and represent $V$ by $1-\alpha/z$.

Each allowed residue disc is a closed $p$-adic ball on rational points, and the logarithmic equation there is a convergent power series in a parameter in $p\Zp$. It has finitely many zeros: otherwise compactness gives an accumulating sequence, and the first nonzero term in the expansion about its limit precludes accumulation. If every term vanished there, \eqref{eq:logderiv} would vanish identically. This proves the asserted finiteness. The argument gives no uniform count as $p$ varies. A separate algebraic argument in Section~\ref{sec:reciprocal} will yield such a bound under a condition on rational factors.

\section{Three points at every depth on a regular cubic}\label{sec:cubic}

We now prove Theorem~A. The first step is independent of the choice of good coefficient prime. The second uses the rank-one unit group of a cubic field. The final step uses only congruences in an \'etale algebra over $\Z_3$.

\subsection{Arithmetic of the cubic boundary}

Return to $f(t)=t^3-5t-5$. Eisenstein's criterion at $5$ proves irreducibility. Its discriminant is
\[
 -4(-5)^3-27(-5)^2=-175=-5^2\cdot7 .
\]
Let $\alpha$ denote the class of $t$ in $E=\Q[t]/(f)$. The order $\Z[\alpha]$ is the full ring of integers. Here is a local verification. The square of the index divides the discriminant of this order by trace-pairing change of basis. Only $5$ could therefore divide the index. At $5$ the extension is totally ramified and $v_5(\alpha)=1/3$. In the basis $1,\alpha,\alpha^2$ the valuations of the nonzero summands $c_i\alpha^i$ of a linear combination with $c_i\in\Q_5$ are distinct modulo $\Z$. The valuation of the sum is their minimum. Nonnegativity implies $v_5(c_i)\ge-i/3$ for each nonzero coefficient, hence $c_i\in\Z_5$. This proves maximality at $5$.

The horizontal zero scheme is $\Spec\OO_E$, hence regular. Theorem~\ref{thm:disc} proves strict minimality of the absolute discriminant outside integral projective transformations. At $7$ the cubic has a multiple root but cannot have a triple root: comparing the $t^2$ coefficient of $(t-a)^3$ forces $a=0$ and then the linear coefficient is wrong. Thus $R=\{5\}$ in Section~\ref{sec:regular}. The rational points passing by their own paths are exactly the primitive solutions of
\begin{equation}\label{eq:cubicnorm}
 |A^3-5AB^2-5B^3|\in\{1,5\}.
\end{equation}

In particular $\infty$ and $-1$ are integral, while $0$ is a solution of the second type and fails integrality at $5$. The common contact there equals $1/3$. By Theorem~\ref{thm:simul} even allowing a rational change of coordinates cannot restore simultaneous integrality of $\infty$ and $0$.

\begin{proposition}\label{prop:cubiclower}
At every good odd prime the points $\infty,-1,0$ belong to every positive-depth locus. They give pairwise distinct local classes at depth one.
\end{proposition}
\begin{proof}
The membership is Proposition~\ref{prop:globaltest}. More concretely, for each $p$ we may take $T=\{5,7,p\}$. The global path to $0$ has the required local representatives $0$ at $7$ and at $p$, and $\infty$ at $5$. Its other local images are trivial in the unipotent cohomology sets.

For separation, choose a real root $\alpha_1>0$ and a nonreal root $\alpha_2$, using the negative discriminant to see that the third root is $\ol\alpha_2$. Since the product of the roots is $5$,
\[
 \alpha_1^3=5(\alpha_1+1)>5=\alpha_1|\alpha_2|^2.
\]
Put $r_0=\alpha_1/\alpha_2$, so $|r_0|>1$. The values of $r_{12}$ at $\infty,0,-1$ are, respectively,
\[
 1,\qquad r_0,\qquad
 \frac{1+\alpha_1}{1+\alpha_2}=r_0^3 .
\]
Their pairwise quotients are not roots of unity. This is an algebraic property and persists under any embedding into a local splitting field. Lemmas~\ref{lem:kummer} and \ref{lem:ratio} separate the localized classes there, which is enough to separate the classes over $\Qp$.
\end{proof}

In particular, the obstruction belongs to the global path map itself. At $5$ the corresponding profinite paths are distinguished from the integral image by the tame test of Section~\ref{sec:finite}, since $5\nmid3$. The use of unipotent coefficients is essential here.

\subsection{A linear equation over the local cubic algebra}

For the rest of the proof fix $p=3$ and set
\[
 R_3=\Z_3[\alpha]=\Z_3[t]/(t^3-5t-5),\qquad
 E_3=E\otimes\Q_3 .
\]
The notation $R_3$ in this section refers to an order, independently of the set $R$ used in Section~\ref{sec:regular}. The polynomial modulo $3$ is $t^3+t+1$. It has the single root $1$ in $\F_3$ and is separable there, since the derivative is $1$. Consequently
\[
 R_3/3R_3\simeq \F_3\times\F_9.
\]
In particular the eighth power of any unit is $1$ modulo $3R_3$. Logarithms of units are computed by
\[
 \log z=\frac18\log(z^8),\qquad
 \log(1+w)=\sum_{j\ge1}\frac{(-1)^{j+1}}{j}w^j
 \quad(w\in3R_3).
\]
These agree with the component logarithms of Section~\ref{sec:abelian}.

The cubic field has signature $(1,1)$, so its unit rank is one. The element $1+\alpha$ is a unit since $f(-1)=-1$, and it has infinite order by the positive real embedding. Its class spans $\mathcal E(E)$ even if it is a proper power in the unit group. The element $\alpha$ is a unit at $3$, and the identity
\[
 3\log\alpha=\log 5+\log(1+\alpha)
\]
holds in $E_3$. Thus the space in Theorem~\ref{thm:logcriterion} is $\Q_3\cdot1+\Q_3\log\alpha$. In chart coordinates we can take
\begin{equation}\label{eq:cubiccharts}
 V(z)=
 \begin{cases}
  z-\alpha,& z\in\Z_3,\\
  1-\alpha/z,& z\in\PP^1(\Q_3)\setminus\Z_3
 \end{cases}
\end{equation}
with $1/\infty=0$. This uses primitive representatives in each chart. For a point on the open these elements are units.

To obtain an equation with integral coefficients, write
\[
 \frac{8\log\alpha}{3}=b_0+b_1\alpha+b_2\alpha^2 .
\]
We determine the coefficients modulo $3$. Squaring $\alpha^3=5\alpha+5$ and then multiplying by $\alpha^2$ gives
\[
 \alpha^8=25(\alpha^4+2\alpha^3+\alpha^2)
          =150\alpha^2+375\alpha+250.
\]
Since $\alpha^8-1\in3R_3$, all the terms of order $j\ge2$ in the logarithm of $\alpha^8$ have valuation at least two. It follows that
\begin{equation}\label{eq:coefflog}
 \frac{8\log\alpha}{3}
 \equiv \frac{\alpha^8-1}{3}
 \equiv 2+2\alpha+2\alpha^2\pmod{3R_3}.
\end{equation}
In particular $b_1,b_2$ are units. Define the integral linear form
\[
 \Lambda(x_0+x_1\alpha+x_2\alpha^2)=b_2x_1-b_1x_2.
\]
Its kernel over $\Q_3$ is exactly $\Q_3\cdot1+\Q_3\log\alpha$, so the first locus is the zero set of the single function $\Lambda(\log V(z))$ on $\XX(\Z_3)$.

\subsection{One simple zero per residue disc}

There are three allowed residue discs since $1$ is the unique rational reduction of a puncture. They have centres $0,-1,\infty$. Each centre is a zero by Proposition~\ref{prop:cubiclower}. Use $h=z-z_0$ at either finite centre $z_0$ and $h=1/z$ at infinity. In every case $h\in3\Z_3$ and \eqref{eq:cubiccharts} gives
\[
 V(z)/V(z_0)=1+hB_{z_0}.
\]
The next table records the terms that decide the calculation. The middle column is in $R_3$ and the last column is modulo $3$.
\begin{center}
\begin{tabular}{@{}cclc@{}}
\toprule
$z_0$ & $B_{z_0}$ & Expansion & $\Lambda(B_{z_0})$\\
\midrule
$0$ & $-1/\alpha$ & $1-\alpha^2/5$ & $1$\\
$-1$ & $-1/(1+\alpha)$ & $4+\alpha-\alpha^2$ & $1$\\
$\infty$ & $-\alpha$ & $-\alpha$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
The first two expansions follow by multiplication using the cubic equation. For instance $(1+\alpha)(\alpha^2-\alpha-4)=1$. The last column follows from \eqref{eq:coefflog}.

For $h\ne0$ and any $B\in R_3$,
\[
 \frac{\log(1+hB)}{h}
 =B+\sum_{j\ge2}\frac{(-1)^{j+1}}j h^{j-1}B^j
 \equiv B\pmod{3R_3}.
\]
Indeed $j-1-v_3(j)\ge1$ for $j\ge2$ and tends to infinity. Applying $\Lambda$ gives
\[
 v_3\!\left(\Lambda(\log V(z))-\Lambda(\log V(z_0))\right)
 =v_3(h).
\]
Thus each centre is the only zero in its disc. This proves
\[
 L_{1,3}(\XX)=\{\infty,-1,0\}.
\]
Nesting \eqref{eq:nest} and the all-depth lower bound complete the calculation of $L_{n,3}$. All integral points occur there and $0$ is nonintegral, proving the integral assertion. This finishes the proof of Theorem~A.

\begin{corollary}
Up to simultaneous sign the primitive solutions of \eqref{eq:cubicnorm} are
\[
 (1,0),\quad (-1,1),\quad (0,1).
\]
The first two have absolute form value one and the third has absolute form value five.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:regular} every such solution is in $\mathcal P$, so it lies in the computed first locus at $3$. Each rational point has exactly two primitive representatives differing by simultaneous sign.
\end{proof}

\subsection{A criterion for other residue-disc calculations}

The argument just used does not rely on the cubic degree for its analytic part. We record a version for arbitrary split or nonsplit \'etale algebras which separates the task of finding centres from the test for uniqueness.

\begin{proposition}\label{prop:discuniqueness}
Let $\XX$ be as in Section~\ref{sec:abelian} and $p$ an admissible prime. For each residue class of $\XX(\F_p)$ suppose we have $z_0\in\mathcal P$ reducing to it. Choose the chart of \eqref{eq:cubiccharts} with $3$ replaced by $p$; at an infinite residue one uses $w=1/z$ and allows $w_0$ to be nonzero. Put $h=z-z_0$ or $h=w-w_0$, respectively. Write $V(z)/V(z_0)=1+hB_{z_0}$. If in each disc there exists a $\Zp$-linear functional on $\OO_A\otimes\Zp$ annihilating $1$ and $\log_p\mathcal E(A)$ after scalar extension and taking $B_{z_0}$ to a unit, then every positive-depth locus consists of the chosen centres.
\end{proposition}
\begin{proof}
Each centre lies in every locus by Proposition~\ref{prop:globaltest}. The ratio has the required linear expression since $V$ is affine in the coordinate on the chosen chart and its value at the centre is a unit. For $h\in p\Zp$ nonzero the series for $\log(1+hB_{z_0})/h$ reduces to $B_{z_0}$ modulo $p$, since $p$ is odd. Applying the functional contradicts the vanishing at two distinct points of the disc forced by Theorem~\ref{thm:logcriterion}. The assertion now follows from \eqref{eq:nest}.
\end{proof}

\section{Changes of model and integral images}\label{sec:variation}

The cubic example has a fractional common contact, so a change of coordinate cannot produce its extra point by transporting two integral sections together. We now study the complementary situation, in which both points can be made integral in another coordinate. This gives an efficient way to build and compare exact loci.

\subsection{Comparison of pointed models}

\begin{proposition}\label{prop:compare}
Let $\XX$ and $\YY$ be complements of reduced horizontal divisors in the integral projective line, with integral base sections. Suppose there is a pointed isomorphism of the generic fibres carrying $\XX(\Zp)$ bijectively to $\YY(\Zp)$ under its extension to $\Qp$, where $p$ is admissible for both models. This isomorphism identifies their Selmer sets at each depth and carries the respective $L_{n,p}$ onto one another.
\end{proposition}
\begin{proof}
Take a common $T$ containing the bad primes of both models and $p$. The isomorphism identifies the Galois representations on the unipotent groups, the path torsors and the local and global cohomology sets. It respects crystallinity, a property of the local torsor with its Galois action. At a prime $\ell\ne p$ each integral local image is the singleton neutral class by \eqref{eq:localneutral}, using separate integral coordinates placing the base points at infinity. Hence the conditions coincide even if the actual subsets of the common generic curve differ at $\ell$. At $p$ the hypothesis on the domains of the local maps identifies the inverse images.
\end{proof}

The hypothesis at $p$ is automatic if the isomorphism extends to the two open models over $\Zp$. One need not extend it over $\Z$. Notice that this result concerns the full Selmer tests for arbitrary witnesses at each depth. Proposition~\ref{prop:globaltest} by itself only compares the paths of rational points.

\subsection{A family of affine equations}

For a polynomial $G(v)\in\Z[v]$ of degree $e\ge2$ separable over $\Q$, with $G(0)=1$, write
\[
 \YY(G)=\Spec\Z[v,G(v)^{-1}]
\]
and take $0$ for the base point. In the reciprocal coordinate $t=1/v$ the monic boundary polynomial is
\begin{equation}\label{eq:reverse}
 f(t)=t^{e+1}G(1/t).
\end{equation}
The factor $t$ accounts for the removed point at infinity in the $v$-line. The constant coefficient of $G$ makes \eqref{eq:reverse} monic, and the nonzero leading coefficient makes $0$ a simple root of $f$ over $\Q$. Thus the model is in the stated genus-zero class, including at primes dividing the leading coefficient. At a prime where the leading coefficient is a unit and $G$ has separable reduction, the boundary is \'etale.

Fix an integer $q\ge2$ and let
\[
 \XX_j=\YY(G(q^js)),\qquad v=q^js,\qquad j\ge0.
\]
Whenever $p\nmid q$ is admissible for the original model, the identification in the coordinate $v$ extends over $\Zp$. By Proposition~\ref{prop:compare} all the loci agree in that coordinate. The integral points satisfy
\begin{equation}\label{eq:dilates}
 \XX_j(\Z)=\{v\in q^j\Z:G(v)=\pm1\}
\end{equation}
under the same identification. In this paragraph we use the invertible function $G$ on the affine chart. By \eqref{eq:unit}, at every depth,
\begin{equation}\label{eq:rootupper}
 v\in L_{n,p}\quad\Longrightarrow\quad G(v)\in\mu_{p-1}.
\end{equation}

\begin{lemma}\label{lem:realroot}
If $G$ has a real root $\eta>M_0>0$, any distinct rational points of the open curve with $v$ in $[0,M_0]$ give distinct local classes at depth one over $\Qp$, for every coefficient prime $p$.
\end{lemma}
\begin{proof}
Embed $\Q(\eta)$ into a finite extension of $\Qp$. On the generic open curve over that extension, $1-v/\eta$ is an invertible function normalized at $0$. For two distinct points the quotient of its values is a positive real number different from $1$ in the original real embedding. It is therefore not a root of unity in any embedding. By Lemma~\ref{lem:kummer} the two classes differ after restriction and application of this function. Hence they differed before restriction.
\end{proof}

\subsection{Two points with distinct classes on a three-puncture model}

Consider
\[
 \XX=\Spec\Z[s,(1+8s-16s^2)^{-1}],\qquad b=0 .
\]
In the coordinate $1/s$ its boundary equation is $t(t^2+8t-16)=0$. The quadratic has discriminant $128$ and constant term $-16$, so $2$ is the only prime of bad reduction. The boundary is reduced, as may also be seen directly from the monic equation. Its three generic points over $\C$ consist of a rational point and two conjugates over a real quadratic field.

\begin{proposition}\label{prop:quadratic}
For this model
\[
 \XX(\Z)=\{0\},\qquad L_{n,3}(\XX)=\{0,1/2\}\quad(n\ge1).
\]
At every odd prime both displayed points occur in all the loci and give distinct depth-one classes.
\end{proposition}
\begin{proof}
Use $G(v)=1+4v-4v^2$ and $v=2s$. On the original model $\YY(G)$ the only possible integral unit value of $G(v)$ is $1$, by reduction modulo $4$. The corresponding integral points are $v=0,1$. On the scaled model only $v=0$ is integral, by \eqref{eq:dilates}. Both points occur in all loci by Proposition~\ref{prop:compare}. The larger real root of $G$ exceeds $1$, so Lemma~\ref{lem:realroot} separates the classes.

For $p=3$ the upper bound \eqref{eq:rootupper} requires $G(v)=\pm1$. The negative value would give $(2v-1)^2=3$, impossible in $\Q_3$ because the valuation of a square is even. The positive value gives precisely $v=0,1$. Returning to $s$ proves the assertion.
\end{proof}

One can see the missing information at $2$ directly. In the reciprocal coordinate $t=1/s$ the point $s=1/2$ becomes $t=2$. Every difference between $2$ and a root of $t(t^2+8t-16)$ has valuation one. For the two nonzero roots this follows by writing them as $-4\pm4\sqrt2$. The common contact is an integer, so Theorem~\ref{thm:simul} predicts the existence of the integral coordinate that we used. In the cubic of Section~\ref{sec:cubic} the value $1/3$ precluded it.

\subsection{Arbitrarily large discrepancies at several primes}\label{sec:many}

We give the construction for Theorem~C. It uses the same polynomial to control the integral points, the local upper bound and the separation of global classes. All the choices are made before a particular $p$ in the prescribed finite set $\mathcal S$ is selected.

\begin{proof}[Proof of Theorem~C]
Choose an integer $q\ge2$ which is a primitive root modulo each $p\in\mathcal S$. Such an integer exists by cyclicity of the multiplicative groups of finite fields and the Chinese remainder theorem. Let $k$ be any positive common multiple of the numbers $p(p-1)$ for $p\in\mathcal S$. Define
\begin{equation}\label{eq:family}
 G(v)=1-q^{k+1}v\prod_{i=0}^{k-1}(v-q^i),
 \qquad \XX_j=\YY(G(q^js))\quad(0\le j\le k).
\end{equation}
Fix one $p\in\mathcal S$. In $\F_p[v]$ the product is $(v^{p-1}-1)^h$ for $h=k/(p-1)$, since each nonzero residue occurs $h$ times. Thus
\[
 \ol G(v)=1-\ol q^{\,k+1}v(v^{p-1}-1)^h,\qquad
 \ol G'(v)=-\ol q^{\,k+1}(v^{p-1}-1)^h .
\]
The derivative identity uses $p\mid h$. Wherever the derivative vanishes the polynomial has value $1$. Its leading coefficient is nonzero. The reduction is therefore separable of the prescribed degree, proving both generic separability and good reduction of \eqref{eq:reverse}. All the scaled models share it since $q$ is a unit at $p$.

For $v\in\Z$, $G(v)\equiv1\bmod q^{k+1}$ with $q^{k+1}>2$. The integral solutions of $G(v)=\pm1$ are exactly the list
\begin{equation}\label{eq:list}
 0,\quad 1,\quad q,\quad q^2,\quad\ldots,\quad q^{k-1}.
\end{equation}
They are distinct because $q\ge2$. Formula \eqref{eq:dilates} selects $0$ and the powers with exponent at least $j$, thus $k+1-j$ points on $\XX_j$. The full list occurs in every locus by comparison with $\XX_0$.

For the reverse containment, every residue $a\in\F_p$ satisfies $\ol G(a)=1$: either $a=0$ or $a^{p-1}=1$. Therefore a point satisfying \eqref{eq:rootupper} has $G(v)=1$, since reduction is injective on $\mu_{p-1}$. The polynomial equation in \eqref{eq:family} gives exactly \eqref{eq:list}, even over $\Qp$. Finally $G(q^{k-1})=1$ and $G(v)$ tends to $-\infty$ on the positive real ray. Lemma~\ref{lem:realroot} applies with $M_0=q^{k-1}$.

All arguments hold for each $p\in\mathcal S$. Taking larger multiples of the prescribed common multiple makes $k$ arbitrarily large.
\end{proof}

\begin{corollary}
For any positive integer $N$ and any prescribed finite nonempty set of odd primes, there is a single reduced horizontal boundary such that at each of those primes and every positive depth at least $N$ distinct locally geometric global classes are missed by global integral points. The classes can be chosen compatibly in depth at each prime. All their localizations at the coefficient prime are distinct at depth one.
\end{corollary}
\begin{proof}
Take $k\ge N$ and the last model $\XX_k$. Only the first entry of \eqref{eq:list} is integral. For the other entries take the global paths of the rational points. They can also be viewed as the compatible systems of paths of integral sections of $\XX_0$ transported along the pointed isomorphism. Distinct localizations imply distinct global classes.
\end{proof}

The number of punctures here grows with $k$; the construction gives no unboundedness statement with the open geometric curve held fixed. For each chosen $k$ the variation of the number of integral sections does take place on a single generic curve.

\section{The neutral class for cyclotomic boundaries}\label{sec:cyclo}

In Section~\ref{sec:cubic} the extra point could be distinguished from the integral points already at the coefficient prime in depth one. It is also possible for an extra point to have the very same first class as the base point. We show that, in the presence of a rational puncture, a rational coincidence with the base class forces a particular cyclotomic configuration. For all these configurations we can compute the full sequence of loci.

\subsection{Characterization by the first class}

Continue to take $b=\infty$ and a monic separable polynomial of degree $d\ge3$. In this section assume there is at least one rational puncture $a$. It is an integer. Use $\mu_\infty$ for the group of all roots of unity in $\Qbar$.

\begin{theorem}\label{thm:cyclo}
For a finite $c\in X(\Q)$ the following are equivalent:
\begin{enumerate}
\item At one admissible prime $p$, the local depth-one class of $c$ equals that of $\infty$.
\item The number $c$ is an integer. With $M=a-c\in\Z\setminus\{0\}$, there is a Galois-stable set $\Omega\subset\mu_\infty$ containing $1$ such that the punctures are exactly
\begin{equation}\label{eq:circle}
 \{c+M\omega:\omega\in\Omega\}.
\end{equation}
\end{enumerate}
Under these conditions the first classes agree at every admissible $p$, and
\[
 L_{n,p}(\XX)=\{\infty,c\}\quad(n\ge1),\qquad
 \XX(\Z)=
 \begin{cases}
 \{\infty,c\},& |M|=1,\\
 \{\infty\},& |M|>1.
 \end{cases}
\]
\end{theorem}

\begin{proof}[Proof of the equivalence]
Pass to a splitting field at an admissible $p$. Equality of first classes implies, by Lemmas~\ref{lem:kummer} and \ref{lem:ratio}, that
\[
 \omega_i=\frac{\alpha_i-c}{a-c}
\]
is a root of unity for each $i$. These are algebraic numbers, so the assertion is independent of the local embedding. They are distinct, form a Galois-stable set $\Omega$, and include $1$. There is a nonreal member $\zeta$ since $d\ge3$.

For the integrality assertion let $M=a-c=u/v$ in lowest terms, $v>0$. The difference $\alpha_i-a=M(\omega_i-1)$ is integral. B\'ezout's relation for $u,v$ now shows that $(\omega_i-1)/v$ is an algebraic integer: it is an integral linear combination of $u(\omega_i-1)/v$ and $\omega_i-1$. If $v\ge2$, every conjugate of $(\zeta-1)/v$ has absolute value strictly less than one, since no conjugate of the nonreal root of unity $\zeta$ equals $-1$. Its nonzero norm would be an integer of absolute value less than one. Thus $v=1$, proving $M,c\in\Z$.

Conversely, for \eqref{eq:circle} the puncture ratios at $c$ are roots of unity. Their local Kummer classes vanish for every coefficient prime. Restriction to a splitting field is injective at depth one, so the first classes agree over $\Qp$.
\end{proof}

In a fixed complex embedding $c$ is determined uniquely by the puncture set. Indeed three distinct points on a circle cannot be collinear, and a circle through three noncollinear points has a unique centre. Thus at most one finite rational point can satisfy the first condition. The calculation below controls all local points passing depth one, including those whose classes are not initially known to be neutral.

\subsection{The upper bound from conjugation}

Set $u=(t-c)/M$ on the generic curve. For every admissible prime, $M$ is a unit there, since otherwise the punctures would all have the same reduction. Choose a nonreal $\zeta\in\Omega$, so $\zeta^{-1}\in\Omega$. Use the two functions
\begin{equation}\label{eq:cyclotomicunits}
 h=\frac{u-\zeta}{u-\zeta^{-1}},\qquad
 g=\frac{\prod_{\omega\in\Omega}(u-\omega)}{(u-1)^d}.
\end{equation}
The first is defined over $K=\Q(\zeta)$, the second over $\Q$. Each has value $1$ at $\infty$. Although $u$ involves division by $M$, the functions are integral units on the respective open models. In the $t$ coordinate the first is a ratio of two monic linear boundary factors over $\OO_K$. The second is $f(t)/(t-a)^d$. Homogenizing cancels the degrees. Locally on the complement the product of boundary factors is invertible, so the individual factors in these ratios are invertible in any local trivialization.

\begin{lemma}\label{lem:CM}
For $z\in L_{1,p}(\XX)$ the two numbers $h(z)$ and $g(z)$ are roots of unity in a completion of $K$ above $p$.
\end{lemma}
\begin{proof}
For $g$ this is Corollary~\ref{cor:unit}. The same corollary supplies a global unit class $c_h\in\mathcal E(K)$ for $h$ by restricting a global witness to $K$. Let $\iota$ be complex conjugation on $K$. This automorphism sends $h$ to $h^{-1}$, and the restricted witness is invariant under $\Gal(K/\Q)$ in cohomology. Hence
\[
 \iota c_h=-c_h .
\]
For clarity, the Galois action here precedes localization at $p$. The automorphism $\iota$ need not preserve the chosen place of $K$ over $p$.

For any global unit $e$ of $K$ the quotient $\iota(e)/e$ is an algebraic unit with every conjugate of absolute value one, since the automorphisms of a cyclotomic field commute with $\iota$. Such a unit is torsion: the powers are algebraic integers of bounded degree with conjugates of absolute value one, hence their minimal polynomials have bounded integral coefficients and there are only finitely many powers. Thus $\iota$ acts as the identity on $\mathcal E(K)$. It follows that $c_h=0$. Lemma~\ref{lem:kummer} gives the assertion for $h$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:cyclo}]
Suppose $z$ is finite and put $y=(z-c)/M$, $\xi=h(z)$. Then $\xi\ne1$ because $\zeta\ne\zeta^{-1}$. We obtain
\[
 y=\frac{\zeta-\xi\zeta^{-1}}{1-\xi}.
\]
In particular $y$ is algebraic. Embed the number field generated by these algebraic numbers and $\Omega$ into $\C$. The first torsion condition gives $|y-\zeta|=|y-\zeta^{-1}|$, so $y$ lies on the real axis. The second gives
\begin{equation}\label{eq:circdistance}
 1=\prod_{\omega\in\Omega\setminus\{1\}}
        \frac{|y-\omega|}{|y-1|}.
\end{equation}
For real $y$ the difference of the squared numerator and denominator of each factor equals $2y(1-\Re\omega)$. Every factor in \eqref{eq:circdistance} exceeds one if $y>0$, and every factor is smaller than one if $y<0$. Consequently $y=0$ and $z=c$.

Conversely, $c-\alpha_i=-M\omega_i$ has valuation independent of $i$ at every prime. Hence $c\in\mathcal P$ and Proposition~\ref{prop:globaltest} gives membership in every locus. The same holds for $\infty$. By nesting there are no other points. Finally $|f(c)|=|M|^d$ because the product of all $\omega_i$ is a rational root of unity. This proves the assertion about integral points.
\end{proof}

\subsection{All roots and selected orbits}

Taking $c=0$ and $\Omega=\mu_m$ with $m\ge3$ yields
\begin{equation}\label{eq:scaled}
 \XX_M=\PP^1_{\Z}\setminus V(T^m-M^m Z^m).
\end{equation}
For every odd $p\nmid mM$ the leading coefficient is a unit and the derivative $m t^{m-1}$ does not vanish at a puncture modulo $p$. All the conclusions of Theorem~\ref{thm:cyclo} hold, with the same answer $\{0,\infty\}$ at every depth. No restriction on $\gcd(m,M)$ is needed. In particular $m=3$, $M=2$, $p=5$ gives a three-puncture example where $0$ is nonintegral and its first class is neutral. This differs from the examples of Sections~\ref{sec:cubic} and \ref{sec:variation}, in which the nonintegral points are already distinguished by first classes.

The full set of roots is unnecessary. For instance $\Omega=\{1,i,-i\}$ gives the affine polynomial $(t-M)(t^2+M^2)$ with $c=0$. The proof uses just the pair of conjugate punctures for the first unit and the rational puncture for the second. It therefore works without a power-map symmetry of the puncture set. In all these cases the calculation of the first locus is sufficient for the upper bound. The lower bound in every quotient comes from the nonabelian local theorem away from $p$.

\section{One equation for all coefficient primes}\label{sec:reciprocal}

The examples above use a small collection of functions to find all possible local points. Here we give a single equation of bounded degree, independent of the prime, whenever the boundary can be divided into three nonempty groups defined over $\Q$.

Write
\[
 f(t)=\prod_{i=1}^{r}F_i(t),\qquad f_i(T,Z)=Z^{d_i}F_i(T/Z),
 \qquad d_i=\deg F_i\ge1.
\]
The polynomials $F_i\in\Z[t]$ are monic and their product is squarefree over $\Q$. The lowercase $f_i$ denote forms in this section and the next. Set
\[
 \mathcal L=\{(a_1,\ldots,a_r)\in\Z^r: \textstyle\sum_i d_i a_i=0\}.
\]
Each $a\in\mathcal L$ determines a unit $u_a=\prod_i f_i^{a_i}$ on $\XX$ with value one at infinity. Indeed the degree condition makes the product independent of the homogeneous lift; locally the individual forms are invertible after trivializing the relevant powers of the hyperplane bundle.

\begin{definition}
A geometric point off the boundary is a \emph{candidate} for this factorization if $u_a$ takes a root-of-unity value there for every $a\in\mathcal L$.
\end{definition}

This definition only tests rationally defined units for the chosen groups of punctures. It need not impose the full condition of Theorem~\ref{thm:logcriterion}. Corollary~\ref{cor:unit} implies that each point of $L_{n,p}(\XX)$ is a candidate over $\ol{\Q}_p$. If $r\ge2$, the rational function $f_1^{d_2}/f_2^{d_1}$ is nonconstant because its zeros and poles have disjoint nonempty supports. Thus the points in question are algebraic over $\Q$. The candidate condition holds at every conjugate, so in proving algebraic relations one may work over $\C$. In particular $\infty$ is a real candidate for every factorization.

There is an antecedent to the uniformity here. Betts \cite[Theorem A]{BettsStoll} gives a prime-independent finite subscheme for a specified quotient of the fundamental group under a rank-zero hypothesis and a dimension condition. On the rational line that dimension condition is fulfilled for at least three Galois orbits of punctures. We will obtain an explicit form in the original coordinates, control the multiplicities of its real candidate roots, and use its degree to count exceptional boundary polynomials. The proof works directly with the displayed functions, also when a group of punctures is a union of several orbits. The use of conjugation is related to the study of cyclotomic points on plane curves by Beukers and Smyth \cite{BS}.

\subsection{The weighted relation}

Choose the first three factors, reordering if necessary, and set
\begin{equation}\label{eq:weights}
 g=\gcd(d_1,d_2,d_3),\qquad e_i=d_i/g,\qquad
 D_*=\frac{d_1d_2d_3}{g}.
\end{equation}
Consider the homomorphism
\[
 \rho:\Q[Z_1,Z_2,Z_3]\longrightarrow\Q[T,Z],
 \qquad Z_i\longmapsto f_i.
\]
Equip its source with the positive weights $e_i$, so a homogeneous form of weight $m$ maps to an ordinary form of degree $gm$.

\begin{lemma}\label{lem:weight}
The kernel of $\rho$ is generated by a weighted homogeneous polynomial $P$ which can be chosen primitive over $\Z$. It is absolutely irreducible. Its weight $E$ satisfies
\begin{equation}\label{eq:hilbert}
 E\le g e_1e_2e_3,\qquad gE\le D_*.
\end{equation}
For each $i$ the quotient $E/e_i$ is an integer and the coefficient of $Z_i^{E/e_i}$ in $P$ is nonzero.
\end{lemma}
\begin{proof}
Any two of the forms $f_i$ have no common projective zero. In particular, over $\C$ the ideal $(f_1,f_2)$ has radical $(T,Z)$ by the Nullstellensatz. It therefore contains all forms of sufficiently high degree. Explicitly, it contains some power of each variable, and monomials of high enough degree are multiples of one of these powers. Every homogeneous form of high degree can then be written as $f_1 a+f_2 b$ with $a,b$ homogeneous of strictly smaller degrees, by taking homogeneous components. Induction on degree shows that $\C[T,Z]$ is finite as a module over $\C[f_1,f_2]$, generated by the finitely many monomials below a fixed cutoff. We use here the elementary Nullstellensatz and lying-over facts in \cite{Stacks}.

The image algebra over $\C$ consequently has transcendence degree two. The kernel after extension of scalars from $\Q$ to $\C$ is the scalar extension of the kernel, by exactness of extension of vector spaces. Over either field the kernel is a homogeneous prime of height one, hence principal. A generator can be chosen weighted homogeneous: if a generator had components of different weights, each component would lie in the ideal, while a multiple of the generator cannot have smaller highest weight. Choose the generator over $\Q$ primitive over $\Z$. The extended ideal is still prime, proving absolute irreducibility.

Each homogeneous piece of the image in weight $m$ has dimension at most $gm+1$. The Hilbert series of the quotient by a single weighted equation of degree $E$ therefore satisfies, for $0<z<1$,
\[
 \frac{1-z^E}{(1-z^{e_1})(1-z^{e_2})(1-z^{e_3})}
 \le \sum_{m\ge0}(gm+1)z^m .
\]
Indeed the series of the ring before taking the quotient is the product of the three geometric series, and multiplication by $P$ is injective and shifts weight by $E$. Multiplication of the inequality by $(1-z)^2$ followed by the limit $z\to1^-$ gives $E/(e_1e_2e_3)\le g$. The second inequality follows from $g^2e_1e_2e_3=D_*$.

It remains to prove the purity of the extreme terms. The morphism
\[
 \C^2\longrightarrow V(P)\subset\C^3,\qquad
 (T,Z)\longmapsto(f_1(T,Z),f_2(T,Z),f_3(T,Z))
\]
is finite, because the same finite generating set used over $\C[f_1,f_2]$ also works over the larger image algebra. It is surjective by lying over. The image contains no nonzero point of any coordinate axis, since two forms cannot vanish together off the origin. In particular $P(1,0,0)\ne0$ and likewise for the other two axes. Weighted homogeneity gives exactly the required pure powers.
\end{proof}

\subsection{Inversion}

Define
\[
 P^\vee(Z_1,Z_2,Z_3)=
 \left(\prod_{i=1}^3 Z_i^{E/e_i}\right)
 P(Z_1^{-1},Z_2^{-1},Z_3^{-1}).
\]
Every exponent in $P$ is bounded in its $i$-th coordinate by $E/e_i$, so this is a polynomial. Its weight is $2E$. It has no common variable factor, because for each variable the corresponding pure term of $P$ yields a monomial in $P^\vee$ in which that variable is absent.

\begin{lemma}\label{lem:recip}
The form
\begin{equation}\label{eq:recip}
 W(T,Z)=P^\vee(f_1(T,Z),f_2(T,Z),f_3(T,Z))
\end{equation}
is nonzero of degree $2gE\le2D_*$.
\end{lemma}
\begin{proof}
No variable divides $P$ by the pure powers of the other variables. Its image in the Laurent polynomial ring remains irreducible and is not a unit. Inversion of all three variables is an automorphism of that ring, and the prefactor in $P^\vee$ is a Laurent unit. Hence $P^\vee$ is irreducible in the Laurent ring. In the polynomial ring any additional nontrivial factor that becomes a Laurent unit would be divisible by some variable, which is impossible. Thus $P^\vee$ is irreducible there as well.

The two irreducible polynomials $P,P^\vee$ have distinct positive weights. Consequently $P^\vee$ does not belong to the ideal generated by $P$. This is exactly the nonvanishing assertion by Lemma~\ref{lem:weight}. The ordinary degree after substitution is $2gE$ and \eqref{eq:hilbert} gives the bound.
\end{proof}

The pure powers in Lemma~\ref{lem:weight} are important. Without them a monomial factor could appear on passing back from the Laurent ring, and the weight argument by itself would give no nonvanishing assertion.

\subsection{Vanishing and real multiplicities}

\begin{theorem}\label{thm:candidates}
Every candidate is a zero of $W$. Every real candidate has multiplicity at least two as a zero of $W$ on $\PP^1$.
\end{theorem}
\begin{proof}
Take a complex homogeneous lift of a candidate and put $z_i=f_i(T,Z)$ for $i=1,2,3$. All three values are nonzero. Since the tests include $z_i^{e_j}/z_j^{e_i}$, the positive real numbers $|z_i|^{2/e_i}$ are equal. Denote their common value by $c$. Thus
\begin{equation}\label{eq:inversion}
 z_i^{-1}=c^{-e_i}\ol z_i .
\end{equation}
The coefficients of $P$ are real, so weighted homogeneity gives
\[
 P(z_1^{-1},z_2^{-1},z_3^{-1})
  = c^{-E}\ol{P(z_1,z_2,z_3)}=0 .
\]
This proves vanishing of $W$.

At a real candidate choose a local real lift depending on a parameter $s$ and write $z_i=z_i(s)$. Let $P_i$ be the partial derivative in the $i$-th variable. Its weight is $E-e_i$ if nonzero. At the given point, $z_i^{-2}=c^{-e_i}$. Differentiating the rational expression first and only then using \eqref{eq:inversion}, we obtain
\begin{align*}
 \frac{d}{ds}P(z_1^{-1},z_2^{-1},z_3^{-1})
 &=-\sum_i P_i(z^{-1}) z_i^{-2}z_i'\\
 &=-\sum_i c^{-E+e_i}P_i(z)c^{-e_i}z_i'\\
 &=-c^{-E}\frac{d}{ds}P(z_1,z_2,z_3)=0 .
\end{align*}
The factor multiplying $P(z^{-1})$ to form $P^\vee(z)$ is a unit at the candidate. The derivative therefore proves multiplicity at least two. This argument does not require the image point on the relation surface to be smooth. At infinity one takes the chart $[1:s]$, for which all three values at $s=0$ are one.
\end{proof}

It follows that $W$ has at most $2D_*-1$ distinct geometric zeros, since infinity is a double zero. The number of real candidates is at most $D_*$. In particular all rational points appearing in the loci at any admissible primes together form a set of size at most $D_*$. The form is over $\Z$, so vanishing in complex embeddings gives vanishing in every $p$-adic embedding of the same algebraic point. This proves the uniform bound in Theorem~D.

\begin{example}
If $d_1=d_2=d_3=1$ then $D_*=1$. The point at infinity accounts for the entire degree of $W$, so no finite candidate exists. More elementarily, the three rational punctures would be three distinct collinear points at the same distance from a finite complex number. This is impossible. The degree bound thus gives an exact result even on integral models where some or all of the three rational punctures collide in special fibres.
\end{example}

\section{Equality and exceptional coefficients}\label{sec:density}

The equation of Section~\ref{sec:reciprocal} depends on the coefficients of the chosen polynomials. Its degree bound does not. We exploit this distinction first to count exceptional tuples, and then to prove an exact result for some fixed families where the upper bound leaves room for a second point.

\subsection{A bound on the orders arising in unit tests}

\begin{lemma}\label{lem:boundedunits}
With the notation of \eqref{eq:weights}, at any candidate every value $u_a$ has order at most $8D_*^2$.
\end{lemma}
\begin{proof}
Every candidate $x$ has degree at most $2D_*$ over $\Q$ by Theorem~\ref{thm:candidates}, with the degree of $\infty$ taken to be one. For the finite points this follows by dehomogenizing the nonzero form $W$. Each $u_a$ is rational over $\Q$, hence $u_a(x)$ lies in the field of definition of $x$. A primitive root of unity of order $h$ has degree $\varphi(h)$. By the prime power formula,
\[
 \frac{\varphi(h)^2}{h}=
 \prod_{\ell^b\parallel h}\ell^{b-2}(\ell-1)^2
 \ \ge\ \frac12.
\]
Indeed each odd prime factor contributes at least one, and only the factor with $\ell=2$, $b=1$ can be smaller. Thus $h\le2\varphi(h)^2\le8D_*^2$.
\end{proof}

This argument controls the orders over all coefficient primes at once. The elementary bound $p-1$ from Corollary~\ref{cor:unit} would not suffice for counting exceptions simultaneously in $p$.

\subsection{Counting ordered tuples}

Fix $r\ge3$ and positive integers $d_1,\ldots,d_r$. Let $N=\sum_i d_i$, and for $B\ge2$ take all ordered tuples of monic polynomials in $\Z[t]$ of those degrees with nonleading coefficients of absolute value at most $B$. Call a tuple admissible if the product is squarefree over $\Q$.

\begin{proposition}\label{prop:count}
The number of admissible tuples with at least one finite candidate for the chosen factorization is
\[
 O_{d_1,\ldots,d_r}(B^{N-r+2}).
\]
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:boundedunits}, all roots of unity that can occur belong to the finite set $\Xi$ of roots of unity of order at most $8D_*^2$. Fix $F_1,F_2$ and assume they are coprime. Every finite candidate $x$ satisfies
\begin{equation}\label{eq:twochoices}
 F_1(x)^{d_2}=\xi F_2(x)^{d_1}
 \quad\text{for some }\xi\in\Xi .
\end{equation}
For each choice of $\xi$ this is a nonzero polynomial equation of degree at most $d_1d_2$. Indeed if it vanished identically the two polynomials would have the same zero support, contradicting coprimality. There are at most $|\Xi|d_1d_2$ possible values of $x$ over $\C$, uniformly in all coefficients.

Fix such an $x$ and, for $i\ge3$, fix every coefficient of $F_i$ except the constant term $c_i$. Write $F_i(t)=F_i^0(t)+c_i$. The equation
\[
 (F_i^0(x)+c_i)^{d_1}=\xi_i F_1(x)^{d_i}
\]
for some $\xi_i\in\Xi$ leaves at most $d_1|\Xi|$ possibilities for $c_i$ even among complex numbers. A single $x$ must work for every $i$. The number of coefficients initially free is $d_1+d_2+\sum_{i\ge3}(d_i-1)=N-r+2$. Multiplying the bounded numbers of choices gives the asserted estimate. Counting some nonadmissible tuples or the same tuple more than once in this upper bound causes no difficulty.
\end{proof}

For completeness, the admissible denominator is of order $B^N$. The discriminant of the product is a nonzero polynomial in all $N$ coefficients, because one may choose disjoint sets of distinct integral roots to obtain a nonzero example. In a box of side $2\lfloor B\rfloor+1$ a fixed nonzero polynomial in $N$ variables vanishes on $O(B^{N-1})$ tuples. For one variable this is the degree bound. For the induction, regard the polynomial as a polynomial in the last variable and separate the tuples where its leading coefficient vanishes. By induction there are $O(B^{N-2})$ such initial tuples and at most $O(B)$ choices of the last variable there. Elsewhere the last variable has boundedly many choices.

Consequently all but a proportion $O(B^{2-r})$ of the admissible tuples have no finite candidate. For each remaining tuple $\infty$ is an integral point and every point in every $L_{n,p}$ is a candidate. This proves both equalities and the density statement in Theorem~D. The estimate averages over ordered factorizations in the stated coefficient box. It makes no assertion for polynomials chosen without specifying such a factorization.

\subsection{Two rational punctures and a real orbit}

We now give an exact criterion that does not require generic coefficients.

\begin{theorem}\label{thm:tworeal}
Suppose the punctures include $a,a+h\in\Z$, with $h=1$ or $h=2$, and a further Galois orbit all of whose members are real. Then for every admissible prime $p$ and every $n\ge1$,
\[
 L_{n,p}(\XX)=\XX(\Z).
\]
Besides $\infty$, the only possible point is $a+h/2$. It occurs exactly when that rational number defines an integral section of the open model.
\end{theorem}
\begin{proof}
Use the factorization into irreducible monic polynomials over $\Q$. Their coefficients are integral, as their roots are algebraic integers. It suffices to determine the finite candidates for this factorization.

For a finite candidate $x$, pass to a complex embedding and set
\[
 \zeta=\frac{x-a}{x-a-h}.
\]
This is a root of unity different from one. For any remaining monic factor $H$ of degree $e$, the value
\begin{equation}\label{eq:ratioH}
 \frac{H(x)}{(x-a-h)^e}
 =\prod_{\lambda:H(\lambda)=0}
 \left(1+(\zeta-1)\left(1-\frac{\lambda-a}{h}\right)\right)
\end{equation}
is also a root of unity. To verify the identity, subtract $1$ from the defining expression for $\zeta$ to obtain $h/(x-a-h)$ and substitute in each factor.

Take $H$ to define the specified totally real orbit. Write $\zeta=\exp(i\theta)$ and $s=\sin^2(\theta/2)$, so $0<s\le1$. For each real $\lambda$ put
\[
 u_\lambda=1-\frac{2(\lambda-a)}h .
\]
Writing each factor in \eqref{eq:ratioH} using $\exp(i\theta/2)$ gives its squared absolute value as $1-s+s u_\lambda^2$. Thus
\begin{equation}\label{eq:amgm}
 1=\prod_\lambda(1-s+s u_\lambda^2).
\end{equation}
If some $u_\lambda=0$, then $\lambda=a+h/2$ is rational, so the orbit consists of just that point. Equation \eqref{eq:amgm} would give $1=1-s$, impossible. Otherwise the $u_\lambda$ are nonzero algebraic integers since $2/h\in\Z$. Their product is a nonzero rational integer. None has square one, since the orbit excludes the two distinguished punctures.

For $0<s<1$ strict weighted arithmetic--geometric mean on the positive real numbers $1$ and $u_\lambda^2$ gives
\[
 \prod_\lambda(1-s+s u_\lambda^2)>
 \prod_\lambda |u_\lambda|^{2s}\ge1,
\]
a contradiction. Hence $s=1$, $\zeta=-1$ and $x=a+h/2$.

Finally, write $x=[m:n']$ in primitive coordinates with $n'>0$. Since $h=1$ or $2$, one has
\[
 |m-an'|=|m-(a+h)n'|=1 .
\]
For any remaining factor $H$, including those with nonreal roots, the left side of \eqref{eq:ratioH} is now a rational root of unity. Its denominator in homogeneous coordinates has absolute value one, so the value of the homogenized $H$ at $[m:n']$ is $\pm1$. Multiplying the factors gives integrality of the midpoint. Conversely every integral point belongs to each locus, by \eqref{eq:nest}.
\end{proof}

\begin{example}
The midpoint need not be absent. Take the two punctures $0,2$ and the orbit of roots of $t^2-2t-1$. The midpoint $1$ gives value $-2$ for this quadratic and is excluded. Replacing the quadratic by $t^2-3t+1$ gives two real conjugate punctures, distinct from $0,2$, and value $-1$ at $1$. Thus the second model has exactly two points at every depth and every admissible prime. The first has just $\infty$.
\end{example}

The restriction on $h$ has an arithmetic role. Under a coordinate change that enlarges the gap between two punctures, the complex distance conditions can be unchanged but a midpoint may cease to be an integral section. For example replace the punctures in the second model of the example by twice each puncture. They are now $0,4$ and the roots of $t^2-6t+4$. At every odd prime admissible for both models the loci in the scaled coordinate are $\{\infty,2\}$ by Proposition~\ref{prop:compare}, while $2$ fails integrality at the prime $2$. Thus even with a totally real boundary, omitting all control on the difference of the rational punctures would not give the conclusion of Theorem~\ref{thm:tworeal}.

\section{Boundary contacts in positive genus}\label{sec:positive}

We change the local geometric setting. Let $K/\Ql$ be finite and $p\ne\ell$. Let $C/K$ be smooth, proper and geometrically connected of genus $g\ge1$. Fix a proper flat regular model $\CC$ over $\OO_K$ and a nonempty reduced horizontal divisor $\DD$. Put
\[
 \XX=\CC\setminus\DD,\qquad X=\XX_K,\qquad
 D=X^c=C\setminus X .
\]
Here $D$ denotes the set of punctures on the generic compactification. We do not require $\CC$ to have semistable reduction or $\DD$ to be \'etale. We use the lower central Kummer map for the common base point on $X$, writing $j_{K,n}$ as before. One can work with an ordinary base point whenever comparing two points in $X(K)$, using one of them as base point by Lemma~\ref{lem:path}. The same comparison works for a common tangential base point, since that point also disappears from the path criterion.

\subsection{Contacts on the original regular model}

By properness, every $x\in X(K)$ gives a section of $\CC$. Its reduction $P$ is a smooth point of the structural morphism. In fact $\OO_{\CC,P}$ is a regular local ring of dimension two. If the uniformizer $\pi_K$ belonged to the square of its maximal ideal, pullback along the section would give $\pi_K\in(\pi_K^2)$ in $\OO_K$. Thus $\pi_K$ is part of a regular system of parameters. The quotient by it is regular, and the residue field is perfect. The smoothness criterion for a flat morphism gives smoothness at $P$.

Let $a$ be a geometric puncture. In a finite extension defining $a$, compare the sections $x,a$ on the base change of $\CC$. If they do not meet, put $i_a(x)=0$. Otherwise take the other parameter $t$ at $P$, so the completed smooth neighbourhood is $\OO_K[[t]]$, and set
\begin{equation}\label{eq:contacts}
 i_a(x)=v_K(t(x)-t(a)).
\end{equation}
Throughout this section the valuation on extensions is normalized by $v_K(\pi_K)=1$. The values can therefore be fractional. A new parameter is a power series with unit linear term and constant term in the maximal ideal. Subtracting its two values factors the difference of the old parameters times a unit. This proves independence of the parameter. Using a larger field does not affect the value.

All the contacts vanish exactly for $x\in\XX(\OO_K)$. For the nontrivial direction note that $\DD$ is proper and has finite fibres because it is horizontal on a relative curve. Each of its closed-fibre points is the specialization of a geometric generic point. For instance, take the normalization of a horizontal component through the given point; the component is finite over the base and the finite extension of $K$ in its function field supplies a section after base change. Thus meeting the special fibre of $\DD$ gives a positive contact with some geometric puncture.

\begin{theorem}\label{thm:contacts}
In the preceding setting, for $x,y\in X(K)$,
\[
 j_{K,2}(x)=j_{K,2}(y)
 \quad\Longrightarrow\quad
 i_a(x)=i_a(y)\qquad(a\in D(\overline K)).
\]
If a contact is positive and the depth-two classes agree, the path classes agree at every depth. In particular, for $n\ge2$,
\begin{equation}\label{eq:saturated}
 j_{K,n}^{-1}\bigl(j_{K,n}(\XX(\OO_K))\bigr)=\XX(\OO_K)
 \quad\text{inside }X(K).
\end{equation}
\end{theorem}

Two filtrations enter the proof. Depth refers to the lower central series, whereas the graph Kummer map below uses a weight filtration in which a loop around a puncture first appears in weight $-2$. We will need only a one-way implication between the tests at level two.

\subsection{The graph input}

Take a finite extension over which the marked curve has split semistable reduction and all punctures are rational. Work with the stable reduction graph $\Gamma$ of the marked curve, with vertex genera, finite metric edges and a half-line at each puncture. Write $\tau$ for retraction to the marked skeleton. Vertex subdivisions at rational distances are allowed. In particular after extension and subdivision we may treat the retractions of the two points as vertices. The point added by such a subdivision has genus zero. We use the graph comparison of Betts and Dogra \cite{BD}; their prime denoting the residue characteristic is our $\ell$ and their coefficient prime is our $p$.

For clarity we extract the precise part needed here. A 2-connected component in the terminology of \cite[Definition 9.3.1]{BD} has a cycle. Such components are compact, contain no bridges and have no open half-edges. The qualification about cycles distinguishes these components from the other blocks of a graph, which can be single bridges. Under subdivision the 2-connected components are unchanged as subsets of the metric graph.

\begin{lemma}\label{lem:graphtwo}
If $j_{K,2}(x)=j_{K,2}(y)$ and $\tau x\ne\tau y$, then $\tau x$ and $\tau y$ lie in the same 2-connected component of $\Gamma$. If $\tau x=\tau y$, the full unipotent classes agree.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:path} the equality of depth-two classes gives a Galois-invariant path in the depth-two quotient between the two points. Restrict it to a finite extension as above. We recall how it gives a nonzero kernel in the graph criterion of \cite[Proposition 6.0.5]{BD}.

For a path torsor let $\mathcal A(x,y)$ denote the completed path space, the continuous dual of its coordinate algebra in the notation of that proposition. It carries the weight filtration $W$ and the monodromy filtration $M$ of \cite[\S\S2--3]{BD}. For a loop group the augmentation ideal lies in $W_{-1}$ and the product respects weight. In particular a loop minus $1$ has weight at most $-1$. More generally, if $u-1$ and $v-1$ have weights at most $-r$ and $-s$, then
\[
 uvu^{-1}v^{-1}-1=(uv-vu)u^{-1}v^{-1}\in W_{-r-s}.
\]
This follows by writing $uv-vu=(u-1)(v-1)-(v-1)(u-1)$. The third lower central group acts trivially modulo $W_{-3}$. Thus the image of our path in $\mathcal A(x,y)/W_{-3}$ is well defined: different lifts differ by that group. Its augmentation is $1$, and it is fixed by inertia.

Choose a tame generator in the comparison and restrict further to obtain unipotent monodromy if necessary. Write $N$ for its logarithm. The path image is killed by $N$ since it is fixed. The filtered Picard--Lefschetz comparison of \cite[Theorem 3.1.6, Remark 3.1.7 and \S3.6]{BD} identifies the path spaces with the graph path spaces for the retractions, respecting $W$, $M$ and the inertia action. One uses the groupoid comparison here, so the assertion concerns the path space with its two specified endpoints.

We detail the passage to the associated graded, since taking a quotient of a path need not preserve its other coordinates. On the completed path space $M_0$ is the full space and the augmentation quotient has monodromy degree zero. The element of augmentation one therefore has nonzero image in $\gr^M_0$ modulo weights at most $-3$. The filtration on each finite weight quotient agrees with the one obtained by taking the corresponding quotient of the $M$-graded pieces. This can also be seen by using a simultaneous splitting of the two vector-space filtrations in a finite quotient: choose bases of the successive quotients of the intersections of the two filtrations and lift them. Since $N$ decreases $M$ by two and preserves $W$, we obtain a nonzero kernel element for
\[
 N:\gr^M_0\mathcal A(\tau x,\tau y)/W_{-3}
      \longrightarrow
     \gr^M_{-2}\mathcal A(\tau x,\tau y)/W_{-3}
\]
on the graph side. A nonzero scaling of the logarithm from a change of normalization is harmless. The graph criterion is over $\Q$; a kernel after extension of scalars to $\Qp$ is equivalent to a kernel there by linear algebra in this finite quotient.

By \cite[Proposition 6.0.5]{BD} the kernel is nonzero exactly when the graph Kummer maps through weight two agree. The near-injectivity assertion of \cite[Theorem 10.0.1]{BD} for distinct rational points then puts them in a common 2-connected component. The theorem gives a more precise involution criterion, unnecessary for the present implication.

For the last assertion of the lemma, if the retractions agree, subdivide at their common rational value. Over a sufficiently large finite extension one can take a regular semistable model in which both points extend off the markings and nodes and reduce to that same component. In an annulus this is subdivision at the valuation of the points, and along a marked end one subdivides out to their common finite distance. The same-component criterion \cite[Theorem 1.3.1]{BD} gives a Galois-invariant full path over $K$. This theorem permits a regular semistable model after finite extension in its reduction condition.
\end{proof}

We recall also a descent argument for the last step. If an open normal subgroup of $G_K$ fixes a point of a finite-depth path torsor, the fixed locus is a torsor under the fixed loop group. In exponential coordinates that group is unipotent. The finite quotient of $G_K$ acts on this torsor, compatibly with its action on the group. A finite group acting on a torsor under a unipotent group over a characteristic-zero field fixes a point: quotient by the last nonzero central layer, use induction, then average in the resulting affine space over that layer. This proves descent at every finite depth. The stabilization argument of Proposition~\ref{prop:full} then gives a full invariant path.

\subsection{From the regular model to the marked skeleton}

The comparison just used involves a semistable marked model, whereas \eqref{eq:contacts} was defined on the original regular model. We give the geometric transfer explicitly. Pass to the completed algebraic closure and use the analytic curve in the sense of Berkovich. We take lengths in valuation units, so the distance between two nested discs of radii $|\pi_K|^a$ and $|\pi_K|^b$ on a radial segment is $|a-b|$.

Let $\Sigma_C$ be the minimal skeleton of the proper curve. Since $g\ge1$, its Euler characteristic is nonpositive and it has a nonempty minimal skeleton. In good reduction this can be a single positive-genus vertex. By Baker, Payne and Rabinoff \cite[Theorem 4.22 and Corollary 4.23]{BPR}, its points are characterized by absence of a closed-ball affinoid neighbourhood. By \cite[Lemma 3.4]{BPR} its complementary components are open balls with one boundary point apiece. We use \cite[Proposition 3.13, Remark 4.25 and Proposition 5.5]{BPR} for refinement, marking and the compatibility of the skeletal and disc metrics.

\begin{lemma}\label{lem:tube}
Let $B$ be the tube of a smooth reduction point $P$ of $\CC$ through which a section passes. Then $B$ is an open unit disc disjoint from $\Sigma_C$, with a single attaching point $v$ towards $\Sigma_C$. If $B$ contains a puncture, $v$ lies on the marked skeleton. Inside $B$ that skeleton consists of the paths from $v$ towards the punctures in $B$, with the punctures themselves omitted. No point of this part inside $B$ lies on a 2-connected component.
\end{lemma}
\begin{proof}
The completed local coordinate $t$ identifies the tube with $|t|<1$. Each of its analytic points has a closed-disc neighbourhood of radius less than one inside the tube. The description of $\Sigma_C$ therefore puts $B$ in one complementary open ball $B'$.

We explain why the inclusion really gives a subdisc with one outer direction. Choose a disc coordinate on $B'$ and subtract the image of $t=0$. The inclusion is an analytic embedding given by a convergent power series
\[
 b_1t+b_2t^2+\cdots,\qquad b_1\ne0 .
\]
It is injective and has no further zero. On each closed subdisc of radius $r<1$ in the value group, the series divided by $t$ is a unit. The unit criterion for a one-variable convergent power series on a closed disc gives $|b_j|r^{j-1}<|b_1|$ for $j\ge2$. Indeed after rescaling to radius one the reduction of a unit normalized to have Gauss norm one must itself be a unit in the polynomial ring over the residue field, hence a nonzero constant. Equivalently one can use the Newton polygon for a zero-free series. Consequently the mapping on the closed subdisc has image the closed subdisc of radius $|b_1|r$. To see surjectivity solve for $t$ by moving the terms of degree at least two to the other side and dividing by $b_1$; the resulting map is a strict contraction of the closed disc into itself. The iteration converges uniformly and gives an analytic inverse. Passing to the union over $r$ proves the subdisc assertion, including the possibility $B=B'$.

The skeleton of the marked curve is obtained by adjoining to $\Sigma_C$ the paths to the marked ends inside the complementary balls. To see this description, in each such ball take the union of the rays to its finitely many markings, inserting vertices at their branch points. The complement of this union off the proper skeleton is again a union of open balls. Between successive vertices one has annuli, and beyond the last vertices punctured open balls. This gives a semistable skeleton. The added finite branches all lead to markings and hence no unmarked finite tree can be pruned. Suppressing two-valent genus-zero vertices preserves the same metric subset. Equivalently this is the minimal marked skeleton from \cite[\S\S3--4]{BPR}. A ray to a point of $B$ passes through its outer point $v$, whereas a ray to a point outside $B$ cannot enter the subdisc. This proves the asserted description. Each new segment inside $B$ is separating or lies on an open half-edge, which excludes a cycle there. A vertex strictly inside $B$ has only such incident directions and cannot belong to a 2-connected component.
\end{proof}

\begin{lemma}\label{lem:segment}
If $x$ reduces to $P$ and $a$ is a puncture in its tube $B$, the contact $i_a(x)$ equals the length of the common initial part of the paths from $v$ to $\tau x$ and from $v$ towards $a$. In particular $\tau x$ is strictly inside $B$.
\end{lemma}
\begin{proof}
In the coordinate $t$ the smallest closed disc containing $x$ and $a$ has radius $|t(x)-t(a)|$. The paths from the outer end towards these two points coincide down to that disc, so their common length is exactly \eqref{eq:contacts}. Until their separation this entire path is on the marked skeleton, because it is part of the path to $a$. Retraction of $x$ keeps that common segment and may extend it if there are further markings in the direction of $x$. It cannot increase the common length with the fixed ray towards $a$. The common length is positive, proving the assertion about $\tau x$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:contacts}]
If either point has positive contact, interchange them if necessary so that $i_a(x)>0$. Lemmas~\ref{lem:tube} and \ref{lem:segment} put $\tau x$ in the part of the marked skeleton inside a single attached disc, outside every 2-connected component. Lemma~\ref{lem:graphtwo} forces $\tau y=\tau x$. Because $v$ lies on the skeleton, a point outside $B$ cannot retract strictly inside $B$. Thus $y$ belongs to the same tube.

For each puncture in the tube the contact is read from the common initial segment in Lemma~\ref{lem:segment}. The two retractions coincide, so the contacts agree. For every other puncture both contacts are zero. Equality of retractions gives equality of full classes by Lemma~\ref{lem:graphtwo}. If neither point has a positive contact there is no assertion left about the contacts. Finally projection from depth $n\ge2$ to depth two and the characterization by vanishing of all contacts give \eqref{eq:saturated}.
\end{proof}

\section{Sharpness and the global qualification}\label{sec:scope}

\subsection{Depth one can miss the contact}

Consider the elliptic curve
\[
 E: \quad y^2=x^3-x
\]
over $\Q_5$, with the origin $O$ at infinity. Its discriminant is a $5$-adic unit. Remove the origin section from the smooth proper model and take $(0,0)$ as a base point on the resulting open curve. For $p\ne5$ the geometric abelianization of the unipotent fundamental group of $E\setminus\{O\}$ is that of $E$. Indeed the localization sequence in geometric cohomology has a single residue coordinate whose Gysin map to degree two of the proper curve is an isomorphism, since the removed point has degree one over the algebraic closure. Equivalently the sole puncture loop is a commutator in the geometric fundamental group.

The resulting depth-one path map is the elliptic Kummer map of the point minus the base point. This follows on the covers given by multiplication by $p^a$ on $E$, whose geometric deck groups give its $p$-adic abelianization. The map vanishes on all of $E(\Q_5)$ after rationalizing. In fact the subgroup of points reducing to $O$ is a formal group with an open pro-$5$ subgroup, and on that subgroup multiplication by $p$ is invertible. The quotient by the open subgroup is finite by compactness. Thus the pro-$p$ completion of $E(\Q_5)$ is finite, and its image in cohomology with $\Qp$ coefficients is zero.

Take a nonzero formal group point specializing to $O$ and compare it with $(0,0)$. The former exists by choosing a sufficiently small nonzero parameter in the formal group. Its contact with the removed section is positive, whereas the latter has contact zero. Their depth-one classes agree. Theorem~\ref{thm:contacts} separates them at depth two. Thus the asserted depth is sharp as a uniform statement in positive genus.

\subsection{Passing from local to integral sections}

Let $C/\Q$ have positive genus, let $\CC/\Z$ be proper, flat and regular with generic fibre $C$, and let $\XX$ be the complement of a nonempty reduced horizontal divisor. Assume $C$ is smooth and geometrically connected and the path maps are defined with a common base point. Fix an odd prime $p$ of good reduction for the marked pair.

\begin{corollary}\label{cor:globalcontact}
Suppose $x\in X(\Q)$ lies in $\XX(\Zp)$ and for some $n\ge2$ its own path class satisfies
\[
 j_{\ell,n}(x)\in j_{\ell,n}(\XX(\Zl))
 \qquad\text{for every }\ell\ne p .
\]
Then $x\in\XX(\Z)$.
\end{corollary}
\begin{proof}
At each $\ell\ne p$ equation \eqref{eq:saturated} gives integrality. At $p$ this is assumed. By properness the rational point extends to a section of $\CC$ over each $\Z_{(\ell)}$. These local extensions agree with the section over some initial dense open of $\Spec\Z$ and are unique by separatedness. They glue to a global section, since a map over a local ring to a scheme of finite presentation extends to a neighbourhood. Its specializations avoid the removed divisor at every prime, as may be tested after completion. Hence it factors through $\XX$.
\end{proof}

No assumption of disjointness of the geometric punctures in special fibres occurs here. A contact can be detected even along a branch of a ramified horizontal divisor. For comparison, in genus zero, if there are at least two distinct geometric reductions at every prime, Proposition~\ref{prop:globaltest} gives the same implication already at depth one. At a prime with just one reduction the contact vector can move along the common diagonal. Section~\ref{sec:regular} measures that movement exactly when the boundary is regular. Geometrically, a positive-genus proper curve has a nonempty minimal skeleton before one introduces punctures. A tube containing a puncture has an outer attachment towards this proper skeleton. The local theorem uses that attachment to measure the length of the path into the tube.

\subsection{Local witnesses and the global image}

For clarity, define three subsets of $\XX(\Zp)$ for a pointed integral model:
\begin{align*}
 I&=\XX(\Z),\\
 A_n&=\{x\in X(\Q)\cap\XX(\Zp):
             j_n(x)\text{ descends to a class in }\SSel_{n,p}(\XX)\},\\
 B_n&=L_{n,p}(\XX).
\end{align*}
Here $I$ and $A_n$ are viewed via the same inclusion of rational points into local points. Then
\[
 I\subseteq A_n\subseteq B_n .
\]
The first inclusion can be strict even when $A_n=B_n$ and the latter is very small. In Theorem~A at $3$ we have $|I|=2$ and $|A_n|=|B_n|=3$. Theorem~C allows $|A_n\setminus I|$ to be arbitrarily large with $A_n=B_n$ at any finite set of prescribed coefficient primes. For a punctured line, $A_n=\mathcal P$ independently of the admissible prime and of $n$. In positive genus Corollary~\ref{cor:globalcontact} gives $A_n=I$ for $n\ge2$.

It is useful to identify what the second inclusion asks. Even for $z\in X(\Q)\cap B_n$, the witnessing $\xi$ in \eqref{eq:locus} is only required to have localization $j_{p,n}(z)$. Two global classes can a priori have this same localization. In addition, the point $z$ in \eqref{eq:locus} need only be $p$-adic. Thus neither the saturation of the local integral image away from $p$ nor injectivity of a particular local Kummer map at $p$ by itself proves the reverse containment $B_n\subseteq A_n$.

For comparison, the global surjectivity condition (SGK) of \cite[\S3.3]{BDCKW} asks that every globally admissible class whose localization at $p$ lies in the integral Kummer image be the class of a global integral point, for large depth. In Theorem~A the three classes are separated at $p$, so the path of $0$ violates that condition at every depth. For the scaled cyclotomic examples the calculation determines the locus but the first classes of the two points coincide. Mere inequality of the point sets should not be used as a proof of failure of (SGK) at that level.

\section{Related results and scope}\label{sec:literature}

\subsection{Integral images in the affine problem}

Kim's treatment of the thrice-punctured line \cite{Kim05} and his construction of unipotent Albanese maps and Selmer varieties \cite{Kim09} lead to several different arithmetic problems, depending on what is imposed at bad places. A useful way to locate Theorem~A is to fix the generic curve and ask which point sets the local maps take as their domains. If a prime of bad reduction of the boundary is inverted on the base, a rational denominator allowed at that prime no longer gives the same discrepancy. For example, the point $0$ in \eqref{eq:opening} is an integral section after inverting $5$.

In \cite[\S\S2.1, 2.7, 3.1]{BDCKW} the first model convention permits the collision at $5$ and still imposes the integral local image there. The same reduced-horizontal convention for genus zero appears in the formulation of Corwin and L\"udtke \cite[Conjecture 1.1 and footnote iv]{CL}. The minimality terminology in these formulations is important: the cubic is already a complement on the integral projective line. Its regular boundary and discriminant minimality were proved separately above. We use no inference from discriminant minimization to any stronger notion of a good marked model.

Dan-Cohen and Wewers \cite{DCW} describe explicit depth-two Chabauty--Kim theory on the split thrice-punctured line. Best et al.\ \cite{Best} develop explicit refined equations at that depth, and L\"udtke \cite{Ludtke} studies the refined problem over $\Z[1/6]$. These works address sets of allowed denominators on a specified model. An arithmetic form of the thrice-punctured line may instead have a cubic field of punctures and no rational puncture at all. In that situation the single equation of Section~\ref{sec:cubic} comes from a nonsplit abelian quotient. Its codimension is supplied by a complex place of the boundary algebra.

There is also a distinction between changing the base field and changing the divisor. The motivic Selmer scheme of the split thrice-punctured line and the number-field polylogarithmic loci are developed in \cite{LMotivic,LiL}. Kim, Li and L\"udtke \cite{KLL} study that line over cyclotomic fields. In Section~\ref{sec:cyclo} the base is $\Q$ and the divisor itself contains a cyclotomic orbit. Passing to a cyclotomic field there is an intermediate step in the descent of a global unit class. In particular the conjugation constraint comes from the rationality of the original witness.

\subsection{Intersections and uniformity}

Leonhardt, L\"udtke and M\"uller \cite{LLM} give general finiteness criteria for the linear and quadratic refined loci of affine hyperbolic curves. In the cubic example the degree-one criterion is already positive, as one sees from \eqref{eq:unitdim}. Finiteness alone leaves open whether the extra value in a residue disc survives the higher tests. The path calculation away from $p$ resolves that question here.

Leonhardt and L\"udtke \cite[Theorem 2.32]{LL1} describe the local Kummer map of a generalized Jacobian away from the coefficient prime in terms of an intersection map. Their treatment works over general local fields of the appropriate residue characteristic and with regular models. For a punctured line, after splitting the boundary, the degree-zero characters are the ratios $r_{ij}$. Evaluating such a character on the divisor of the point minus $\infty$ gives precisely a difference of the contacts in Section~\ref{sec:local}. Our proof in that section explains why, for the line, no further distinction between those local points is available in any lower central quotient. The logarithmic forms used for affine Chabauty in \cite{LL1,LL2} also provide context for \eqref{eq:logderiv}: in the present setting these forms become ordinary logarithmic derivatives of puncture ratios after scalar extension.

Quantitative bounds in Chabauty--Kim theory arise from several different mechanisms. Balakrishnan and Dogra \cite{BDheight,BDeff} study quadratic Chabauty through $p$-adic heights and effective estimates. Betts \cite{BettsWeights} uses weight filtrations on Selmer schemes for effective bounds on integral points. Betts, Corwin and Leonhardt \cite{BCL} give bounds under specified conjectural inputs in the projective setting. In Theorem~D the parameter held fixed is the list of degrees of groups of punctures, and the counting statement concerns the coefficients of their equations. The argument bounds algebraic candidates before selecting any coefficient prime.

In particular, for the case of three or more orbits, one should compare the conclusion carefully with \cite[Theorem A]{BettsStoll}. There the compact Jacobian has rank zero automatically in genus zero. Its Picard-number term is zero, and the orbit term in the theorem is the number of closed punctures minus one. The resulting prime-independent scheme describes the locus for a specified quotient which in genus zero retains split Tate directions. Our reciprocal polynomial is an explicit containing equation, with a degree bound and a multiplicity property in the original coordinates. We have not identified its entire zero scheme with any Chabauty--Kim locus. Even at the level of roots of unity, Section~\ref{sec:reciprocal} used just some of the character conditions.

\subsection{Local comparison and finite descent}

The general local theory of Betts and Dogra \cite{BD} identifies unipotent path data with information on reduction graphs. Their relative Oda--Tamagawa criterion in Theorem~1.3.1 and its finite-depth version in Remark~1.3.2 concern arbitrary pairs on hyperbolic curves. In Theorem~\ref{thm:contacts} the smaller depth two is enough because the points of the skeleton required for a positive contact lie on attached trees, beyond the part where distinct points can share the graph class through weight two. The conclusion gives a separate length for each marking on an initially specified regular model.

Finally the implication in \cite[Theorem A]{BKL} uses refined equality at a density-one set of primes to deduce a statement about locally geometric sections. For the cubic, Proposition~\ref{prop:full} shows that the equality hypothesis of that implication fails at every good odd prime. This gives no counterexample to the implication. The finite torsor in Section~\ref{sec:finite} shows directly that at the place of collision one cannot replace the unipotent path by a profinite path between the same local witnesses.

The examples suggest a distinction between questions about the integral model and questions about the residual global image. A formulation on the punctured line might first ask for equality with the set $\mathcal P$ of rational points that have the correct local path classes. Theorems~A and C determine that equality for particular models and primes, and Theorems~\ref{thm:cyclo} and \ref{thm:tworeal} do so for whole families at every admissible prime. The argument does not settle such an equality for arbitrary punctured lines. For positive genus, where the same rational-path test recovers integrality at depth two, the global issue described in Section~\ref{sec:scope} remains.

\paragraph{Acknowledgment.}
The marked-line and tame-inertia calculations in the anonymous $\GL_n$ collection described by Sutherland \cite{Gln} motivated the use of elementary root comparisons here. The Kummer, inertia and graph arguments above specify their own mathematical inputs.


\begin{thebibliography}{99}

\bibitem{BPR}
M. Baker, S. Payne and J. Rabinoff,
\emph{On the structure of nonarchimedean analytic curves}.
Contemporary Mathematics \textbf{605} (2013), 93--121.
\arx{1404.0279}.

\bibitem{BDCKW}
J. S. Balakrishnan, I. Dan-Cohen, M. Kim and S. Wewers,
\emph{A non-abelian conjecture of Tate--Shafarevich type for hyperbolic curves}.
\arx{1209.0640v4}. In particular \S\S2.1--2.8, 3.1 and 3.3.

\bibitem{BDheight}
J. S. Balakrishnan and N. Dogra,
\emph{Quadratic Chabauty and rational points I: $p$-adic heights}.
\arx{1601.00388}.

\bibitem{BDeff}
J. Balakrishnan and N. Dogra,
\emph{An effective Chabauty--Kim theorem}.
\arx{1803.10102}.

\bibitem{Best}
A. J. Best, L. A. Betts, T. Kumpitsch, M. L\"udtke, A. W. McAndrew, L. Qian, E. Studnia and Y. Xu,
\emph{Refined Selmer equations for the thrice-punctured line in depth two}.
\arx{2106.10145}.

\bibitem{BettsWeights}
L. A. Betts,
\emph{Weight filtrations on Selmer schemes and the effective Chabauty--Kim method}.
\arx{2106.01218}.

\bibitem{BettsStoll}
L. A. Betts,
\emph{On a non-abelian analogue of a conjecture of Michael Stoll}.
\arx{2508.19947}.

\bibitem{BCL}
L. A. Betts, D. Corwin and M. Leonhardt,
\emph{Bounds on the Chabauty--Kim locus of hyperbolic curves}.
\arx{2206.11085}.

\bibitem{BD}
L. A. Betts and N. Dogra,
\emph{The local theory of unipotent Kummer maps and refined Selmer schemes}.
\arx{1909.05734v2}. In particular Theorems 1.3.1, 3.1.6 and 10.0.1, Remark 3.1.7 and Proposition 6.0.5.

\bibitem{BKL}
L. A. Betts, T. Kumpitsch and M. L\"udtke,
\emph{Chabauty--Kim, finite descent, and the Section Conjecture for locally geometric sections}.
\arx{2305.09462v2}. In particular Definitions 1.5 and 2.16 and Conjecture 1.7.

\bibitem{BS}
F. Beukers and C. J. Smyth,
\emph{Cyclotomic points on curves}.
In \emph{Number Theory for the Millennium}, I (Urbana, IL, 2000),
A K Peters, 2002, 67--85.
\href{https://webhomes.maths.ed.ac.uk/~chris/preprints/beukers_smyth.pdf}{Authors' text}.

\bibitem{CL}
D. Corwin and M. L\"udtke,
\emph{Computations in mixed elliptic motivic Chabauty--Kim: initial report}.
5 April 2026, Conjecture 1.1 and footnote iv.

\bibitem{DCW}
I. Dan-Cohen and S. Wewers,
\emph{Explicit Chabauty--Kim theory for the thrice punctured line in depth two}.
\arx{1209.0276}.

\bibitem{Evertse}
J.-H. Evertse,
\emph{On equations in $S$-units and the Thue--Mahler equation}.
Inventiones Mathematicae \textbf{75} (1984), 561--584.

\bibitem{Kim05}
M. Kim,
\emph{The motivic fundamental group of the projective line minus three points and the theorem of Siegel}.
\arx{math/0409456}.

\bibitem{Kim09}
M. Kim,
\emph{The unipotent Albanese map and Selmer varieties for curves}.
\arx{math/0510441}.

\bibitem{KLL}
M. Kim, X. Li and M. L\"udtke,
\emph{Nonabelian Chabauty for the thrice-punctured line over cyclotomic fields}.
\arx{2609.01128}.

\bibitem{KT}
M. Kim and A. Tamagawa,
\emph{The $\ell$-component of the unipotent Albanese map}.
\arx{math/0611384}.

\bibitem{LL1}
M. Leonhardt and M. L\"udtke,
\emph{Affine Chabauty I}.
\arx{2511.15949v3}.

\bibitem{LL2}
M. Leonhardt and M. L\"udtke,
\emph{Affine Chabauty II}.
\arx{2602.05643v2}.

\bibitem{LLM}
M. Leonhardt, M. L\"udtke and J. S. M\"uller,
\emph{Linear and quadratic Chabauty for affine hyperbolic curves}.
\arx{2301.11193}.

\bibitem{LiL}
X. Li and M. L\"udtke,
\emph{Polylogarithmic Chabauty--Kim loci over number fields}.
\arx{2608.20615}.

\bibitem{Ludtke}
M. L\"udtke,
\emph{Refined Chabauty--Kim computations for the thrice-punctured line over $\Z[1/6]$}.
\arx{2402.03573}.

\bibitem{LMotivic}
M. L\"udtke,
\emph{The motivic Selmer scheme of the thrice-punctured line}.
\arx{2608.11509}.

\bibitem{MilneANT}
J. S. Milne,
\emph{Algebraic Number Theory}.
Course notes, version 3.08 (2020).
\href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{Text}.

\bibitem{MilneCFT}
J. S. Milne,
\emph{Class Field Theory}.
Course notes, version 4.03 (2020).
\href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{Text}.

\bibitem{SerreLF}
J.-P. Serre,
\emph{Local Fields}.
Graduate Texts in Mathematics \textbf{67}, Springer, 1979, Chapter IV.
\href{https://link.springer.com/book/10.1007/978-1-4757-5673-9}{Publisher's edition}.

\bibitem{Stacks}
The Stacks Project Authors, \emph{The Stacks Project}.
Tags \href{https://stacks.math.columbia.edu/tag/03PK}{03PK} (Kummer theory),
\href{https://stacks.math.columbia.edu/tag/00FS}{00FS} (Hilbert Nullstellensatz)
and \href{https://stacks.math.columbia.edu/tag/00GH}{00GH} (finite and integral ring extensions).

\bibitem{Gln}
A. V. Sutherland,
\emph{Verification files for Lean proofs of Langlands reciprocity for $\GL_n$ and related results}.
\href{https://math.mit.edu/~drew/gln/}{MIT, Department of Mathematics}.

\bibitem{Thue}
A. Thue,
\emph{\"Uber Ann\"aherungswerte algebraischer Zahlen}.
Journal f\"ur die reine und angewandte Mathematik \textbf{135} (1909), 284--305.
\href{https://doi.org/10.1515/crll.1909.135.284}{Original article}.

\end{thebibliography}
\end{document}